\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{xcolor,fancyhdr,booktabs}
\definecolor{ink}{HTML}{143448}
\definecolor{accent}{HTML}{086A68}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
pdfauthor={Yunkang Wang},pdftitle={Integer thresholds and the Lee-Yang edge of the cubic Ising model},
pdfsubject={Local large deviations for the ferromagnetic Ising model}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\cov}{\operatorname{Cov}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\eps}{\varepsilon}

\newcommand{\pc}{p_{\mathrm c}}

\newcommand{\note}[1]{\par\smallskip\noindent{\sffamily\bfseries\color{accent}#1}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\!:#1}}
\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\Kc}{K_{\rm c}}

\newcommand{\cP}{\mathcal P}

\newcommand{\cF}{\mathcal F}

\newcommand{\dd}{\,\mathrm d}

\numberwithin{equation}{section}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\HH}{\mathcal H}

\newcommand{\bin}{\operatorname{Bin}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\atanh}{\operatorname{arctanh}}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Ang}{\alpha}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\color{accent}\bfseries MATHEMATICAL PHYSICS
\enspace / \enspace FERROMAGNETS AND POSITIVE SERIES}\par
\vspace{6pt}
\noindent{\fontsize{22}{25}\selectfont\bfseries\color{ink}
Integer thresholds and the Lee--Yang edge\\
of the cubic Ising model\par}
\vspace{8pt}
\noindent{\large Yunkang Wang}\hfill{\small 25 December 2026}\par
\medskip\hrule\medskip
\noindent\textbf{Abstract.}
We study the strong-field coefficients of the nearest-neighbour
ferromagnetic Ising model on $\mathbb Z^3$. At order $n$ in
$\operatorname{sech}^2 h$, Hou's bond-polynomial representation gives
a monotone Bernstein row of degree $6n$ in $p=1-e^{-2K}$. We interpret
this row as the distribution function of an integer threshold.
Deleting one bond yields a positive renewal series for a second array.
A comparison between the arrays and an equal-weight moment estimate
then give a uniform $O(\log^2(2n))$ error in the logarithm of every
positive entry, including the extreme ranks. The rate function and the
Lee--Yang edge determine one another by a pair of variational formulae.
A finite-graph differential inequality controls the change of
magnetisation across the binomial averaging window. At criticality,
one entry per row determines, and is determined by, the critical
isotherm at the level of logarithmic exponents and regular variation.
We also derive an Euler product with nonnegative integer exponents
and a joint zero-free region in complex field and coupling.


\medskip
\note{Scope.}The variational formulae use coefficients of increasing
order. Evaluating the limiting rate, the critical coupling and the
three-dimensional exponents remains outside the conclusions of this paper.
The final section describes the use of generative AI in developing the proofs.

\medskip
\begingroup\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\section{The pressure and two questions about its coefficients}\label{sec:intro}

On a cubic torus $G=(V,E)$ of side $l$, let
\[
 Z_G(K,h)=\sum_{\sigma\in\{-1,1\}^V}
 \exp\left(K\sum_{xy\in E}\sigma_x\sigma_y+h\sum_{i\in V}\sigma_i\right),
 \qquad
 \Pi(K,h)=\lim_{l\to\infty}|V|^{-1}\log Z_G(K,h).
\]
The coupling $K\ge0$ and the field $h$ are dimensionless. We write
$d=6$ for the \emph{degree}, counting each unoriented bond once.
Set
\[
 t=e^{-2K},\qquad p=1-t,\qquad u=\frac p{1-p},\qquad
 w=\tanh h,\qquad s=1-w^2,\qquad z=e^{-2h}.
\]
Unless specified otherwise $h>0$. Write $m(K,h)=\partial_h\Pi(K,h)$,
$M(p)=m(K,0+)$ and $\pc=\inf\{p:M(p)>0\}$. The endpoint convention is
$M(1)=1$. Write $K(p)=-\tfrac12\log(1-p)$ for $p<1$ and
$\Kc=K(\pc)$. Put
\begin{equation}\label{eq:momentsetup}
 \frac{m(K,h)}{w}=\sum_{n\ge0} A_n(p)s^n,\qquad
 \beta_n=4^{-n}\binom{2n}{n},\qquad H_n(p)=A_n(p)/\beta_n.
\end{equation}
We ask what happens if we keep the temperature degree at each field order,
then examine a \emph{single} entry of the resulting array. A second question
is whether the exponential scale of these entries determines the singularity
of the pressure nearest the origin in the complex field.

\subsection{Two arrays}

The finite prescription in Section~\ref{sec:local} determines the following
polynomial directly from finite-graph data.
\begin{equation}\label{eq:defC}
 C_n(u)=\sum_{j=0}^{dn}C_{n,j}u^j
       =4^n(1+u)^{dn}A_n\left(\frac u{1+u}\right).
\end{equation}
Set $C_0=E_0=1$. For $n\ge1$ define
\begin{equation}\label{eq:defineb}
 b_{n,j}=\frac{C_{n,j}}{\binom{2n}{n}\binom{dn}{j}},\qquad
 E_{n,j}=\frac{j C_{n,j}-(dn-j+1)C_{n,j-1}}{dn},\qquad
 E_n(u)=\sum_{j=0}^{dn}E_{n,j}u^j.
\end{equation}
Extend $C_{n,j},E_{n,j}$ by zero outside the displayed range.
Extend $b_{n,j}$ by zero for $j<0$ and by one for $j>dn$.

\begin{theorem}[Thresholds, extending the planar formulation of Hou]\label{th:threshold}
Both arrays have nonnegative integer entries. In row $n\ge1$ their
respective supports are $[n,dn]$ and $[n,dn-d+1]$ in the integers.
The numbers $b_{n,j}$ increase weakly from zero to one. Define an integer
$J_n$ by $\Pp(J_n\le j)=b_{n,j}$ and take $U_n\sim\bin(dn,p)$ independent
of $J_n$. Then $H_n(p)=\Pp(U_n\ge J_n)$ and
\begin{equation}\label{eq:pressure}
 \boxed{\displaystyle
 \Pi(K,h)=\frac d2K+|h|+
         \sum_{n\ge1}\frac{\beta_n s^n}{2n}\,\Pp(U_n<J_n).}
\end{equation}
This holds for all real $h$. The tail past $N\ge1$ is between zero and
$s^{N+1}/\sqrt{\pi N}$, uniformly in $K$. Moreover
\begin{equation}\label{eq:weak}
       H_n(p)\to M(p),\qquad \frac{J_n}{dn}\ \Longrightarrow\ dM.
\end{equation}
Here $dM$ denotes the probability measure with distribution function $M$.
\end{theorem}

\subsection{A local rate and the edge}

Let $\mu_p$ be the limiting probability measure of Lee--Yang zeros under
$e^{i\theta}\mapsto x=\cos^2(\theta/2)$. Set
\[
 R(p)=\max\supp\mu_p=\cos^2\Ang(p),\qquad L(p)=-\log R(p).
\]
Thus $\Ang(p)$ is the angular distance to the support measured in the
\emph{field} variable, half the corresponding angle in the fugacity.
For $v\in\mathbb R$ put
\begin{equation}\label{eq:rate}
 \begin{split}
 \cP(v)&=\log4+d\log(1+e^v)-L\left(\frac{e^v}{1+e^v}\right),\\
 S(q)&=\inf_{v\in\mathbb R} \{\cP(v)-dqv\},\qquad 1/d\le q\le1,\\
 I(q)&=\log4+d\HH(q)-S(q),\qquad
        \HH(q)=-q\log q-(1-q)\log(1-q).
 \end{split}
\end{equation}
Use $0\log0=0$ and
$D(q\Vert p)=q\log(q/p)+(1-q)\log((1-q)/(1-p))$.

\begin{theorem}[Individual ranks]\label{th:localrate}
The function $\cP$ is convex, $S$ is continuous and concave, and for
$W=C,E$ one has, uniformly over all nonzero entries,
\begin{equation}\label{eq:entropy}
 0\le nS(j/(dn))-\log W_{n,j}\le c_*\log^2(2n).
\end{equation}
Here $c_*$ is an absolute constant for the cubic lattice. In particular
$\log\Pp(J_n=j)$ and $\log\Pp(J_n\le j)$ both equal
$-n I(j/(dn))+O(\log^2(2n))$ at positive positions of the respective rows $0\le j\le dn$.
For $0<p<1$ and $1/d\le q\le1$ the inverse formulae are
\begin{equation}\label{eq:dual}
 \boxed{\begin{aligned}
 L(p)&=\min_{1/d\le q\le1}\{I(q)+dD(q\Vert p)\},\\
 I(q)&=\sup_{0<p<1}\{L(p)-dD(q\Vert p)\}.
 \end{aligned}}
\end{equation}
The continuous nonincreasing function $I$ vanishes exactly on $[\pc,1]$.
For each slope $q\in[1/d,1]$, the sequence
$-n^{-1}\log b_{n,\lfloor dnq\rfloor}$ determines $I(q)$ in the limit.
Varying $q$ then determines the whole edge function.
\end{theorem}

There are two concrete ways to dispense with the unknowns in
\eqref{eq:rate}. One can recover $S$ from the entries by
\eqref{eq:entropy}. Alternatively, for every $v$ one has
\begin{equation}\label{eq:intsup}
 \cP(v)=\sup_{n\ge1}\frac1n\log E_n(e^v)
       =\sup_{n\ge1,\,j:E_{n,j}>0}\frac{\log E_{n,j}+jv}{n}.
\end{equation}
Section~\ref{sec:envelope} gives a uniform finite-order estimate for
$\cP$ in terms of $C_n$. These formulae involve no complex-field oracle.

\subsection{Critical information}

\begin{theorem}[Critical limits]\label{th:critical}
As $p\uparrow\pc$, the logarithmic lower and upper exponents of $I(p)$
with respect to $\pc-p$ agree separately with those of $\Ang(p)^2$.
These exponents are the liminf and limsup of the log of each function
divided by $\log(\pc-p)$.
If either function is regularly varying as a function of $\pc-p$, then
$I(p)\sim L(p)\sim\Ang(p)^2$. If the logarithmic exponent of $\Ang$ exists,
it is at least $3/2$.

Write $f(h)=m(\Kc,h)$ and $B_n=b_{n,\lfloor dn\pc\rfloor}$. Then
\begin{equation}\label{eq:exponent}
 \lim_{h\downarrow0}\frac{\log f(h)}{\log h}=\sigma
 \quad\Longleftrightarrow\quad
 \lim_{n\to\infty}\frac{-\log B_n}{\log n}=\frac{\sigma}{2}.
\end{equation}
Regular variation of $f$ at zero with index $\sigma$ is equivalent to
regular variation of $B_n$ at infinity with index $-\sigma/2$. In that case
\begin{equation}\label{eq:criticalasymp}
 B_n\sim\frac{\sqrt\pi}{\Gamma((1-\sigma)/2)}\, f(n^{-1/2}).
\end{equation}
There is an integer-only prescription for the ranks in these statements
using one larger row to locate the slope.
\end{theorem}

The two assertions capture different information. Exponential rates locate
the edge, while even a factor $\exp(O(\log^2 n))$ can mask the power law at
the critical slope. A separate argument will remove the binomial averaging
at that scale.

\subsection{What is inherited and what is proved here}

\paragraph{Field series.}
The moment approach goes back at least to Bessis, Drouffe and Moussa
\cite{BDM}, Barnsley, Bessis and Moussa \cite{BBM} and
Moussa \cite[p.~316, Eq.~(43)]{Moussa}. In comparing positivity
statements the basis matters. Positivity in a Bernstein basis in $p$
does not settle positivity in ordinary powers of $t^2$ after factoring
out $(1-t^2)^n$.

In the notation of Li, Li, Qi and Sun \cite{LLQS}, at $d=6$,
\[
 4^n A_n(p)=2(1-t^2)^n\operatorname{Pal}_n(t^2),\qquad
 C_n(u)=2[u(2+u)]^n(1+u)^{4n}\operatorname{Pal}_n((1+u)^{-2}).
\]
Indeed their pressure correction has coefficient
$(1-t^2)^n\operatorname{Pal}_n(t^2)/(n4^n)$ in $s$.
Differentiation gives the first identity and homogenisation the second.
Summing the elementary part in \eqref{eq:pressure} recovers the same
pressure expansion. Their Sections~5 and 8 also address reconstruction
from moments. The infinite series used here fall outside the finite
forms excluded in their Theorems~6.6 and 6.8.

\paragraph{Thermal coefficients.}
The closest antecedent is the 19 December manuscript of Xiang-Jian Hou
\cite{Hou}. Its bond-polynomial theorem already gives the per-vertex
degree constraint, including the extra degree saved on a marked bond.
We translate the statement exactly in Section~\ref{sec:positive}.
The same manuscript constructs the monotone integer-normalised
Bernstein table on the square lattice, samples pressure and magnetisation
from it, and proves uniform convergence of the table to the
spontaneous magnetisation curve. In that notation
$\gamma_{n,j}=b_{n,j}$ and $\lambda_{n,j}=C_{n,j}$ for $d=4$.
The auxiliary random variable $J_n$ simply realises all the Bernoulli
success probabilities of one monotone row on a single probability space.
The threshold interpretation, the cubic degree $6n$ and the weak limit
in Theorem~\ref{th:threshold} are direct extensions of that work.
Hou also gives the planar critical-column amplitude \cite{HouTable}
and an averaged Tauberian relation \cite{HouLaw}.
We cite fixed source revisions because the contents and paths changed.

H\"ubner \cite[Theorem~4 and Corollary~7]{Hub} studies the cubic
nearest-neighbour energy coefficients and obtains convergence in total
variation for measures in the continuous coupling with distribution
functions $H_n$, after change of coordinates. The discrete measures
in \eqref{eq:weak} have these functions as binomial averages and we
assert weak convergence for them. For critical intervals from finitely
many coefficients see \cite{HouInt,HubInt}. Our rank location rule
serves an asymptotic purpose and can require a much larger row.

\paragraph{Individual entries.}
The main issue is how much is lost in passing from a row sum to a
prescribed integer entry. The one-edge identity itself occurs in
\cite{Hou}. We use it together with the incident-edge inequality
\eqref{eq:bridge} to concatenate exact lengths and marks. A torus
moment bound controls the concave majorant. Lemma~\ref{lem:halving}
then recovers all individual entries with the error in
\eqref{eq:entropy}. Convex duality gives \eqref{eq:dual}. Separately,
Sections~\ref{sec:thermal}--\ref{sec:diagonal} remove the binomial
average to an accuracy sufficient for a two-way critical comparison,
even without assuming the existence of a three-dimensional exponent.
Neither a row-sum estimate alone nor the logarithmic error in
\eqref{eq:entropy} gives that comparison.

\paragraph{Other critical results.}
Pei \cite{Pei} gives polynomial field decay, and Li, Mei and Xia
\cite{LMX} relate the isotherm to spatial correlations, with a
conclusion on exponents if the two-point exponent exists.
Goel \cite{Goel} announces stronger conclusions on the existence of
exponents. None of those claims is an input here. The exponent of
$\alpha(p)$ as $p\uparrow\pc$ describes closure of the angular gap.
It differs from the exponent of the singularity \emph{at} an edge
at fixed temperature. For comparison of the planar gap with a spatial
mass see \cite{BCS}. Our inputs on the real axis include
\cite{KS,FKG,DCT,Ott,ADS}. The auxiliary power bounds used below
are proved in Section~\ref{sec:coarse}.

\section{Local construction and the moment identity}\label{sec:local}

\subsection{A finite input for each row}

Fix a root $o$. Let $B$ be the lattice ball of graph radius $\ell+1$
centred at $o$ and use separate variables $z_i$ in
\begin{equation}\label{eq:strong}
 D_B(\boldsymbol z;t)=\sum_{S\subset B}t^{|\partial S|}
                              \prod_{i\in S} z_i,\qquad
 c_\ell(t)=-[z^\ell]\left.
            \frac{z_o\partial_{z_o}D_B}{D_B}\right|_{z_i=z}.
\end{equation}
The edge boundary is counted in the full lattice. This is finite polynomial
division through degree $\ell$, with constant denominator coefficient one.
In particular $c_\ell\in\Z[t]$, $\deg c_\ell\le d\ell$. The formula for
the first array is
\begin{equation}\label{eq:Cexplicit}
 C_n(u)=(1+u)^{dn}\left\{\binom{2n}{n}
        +2\sum_{\ell=1}^n\binom{2n}{n-\ell}
                   c_\ell\big((1+u)^{-1}\big)\right\}.
\end{equation}
The second array is given by \eqref{eq:defineb}.

\begin{lemma}[Locality]\label{lem:local}
The rule \eqref{eq:Cexplicit} agrees with \eqref{eq:defC}. A torus of
side larger than $4n+4$ has the same first $n$ field coefficients as
the infinite lattice. These statements hold coefficient by coefficient
in the thermal variable.
\end{lemma}
\begin{proof}
Relative to all spins positive, a negative set $S$ on the torus has
weight $t^{|\partial S|}\prod_{i\in S}z_i$. The ratio in
\eqref{eq:strong} is the probability the root is negative. In the formal
logarithm of the denominator, any monomial with disconnected support
vanishes. Indeed setting the variables off that support to zero makes
the partition sum a product over the components. The derivative at the
root selects monomials containing it. At total degree $\ell$ the support
therefore lies within distance $\ell-1$ and the incident edges within
distance $\ell$. This proves stabilisation. The same argument applies
with marked vertices and a fixed finite number of edge deletions.
One can take derivatives of the logarithm and form products to
obtain the corresponding local expectations.

On the torus, $m_G=|V|^{-1}\partial_h\log Z_G$ has expansion
$1+2\sum_{\ell\ge1} c_{\ell,G}z^\ell$. The roots of the normalised
fugacity polynomial are $e^{i\theta_j}$, $1\le j\le |V|$, by the
Lee--Yang theorem \cite{LY}. Logarithmic differentiation gives
\[
 m_G=\frac1{|V|}\sum_j\frac{1+ze^{-i\theta_j}}{1-ze^{-i\theta_j}},
 \qquad |c_{\ell,G}|\le1 .
\]
Thus the stabilised series is the physical positive-field magnetisation
for $|z|<1$ on the positive real axis, by compact convergence or by
integrating and using the thermodynamic limit. Since
$s=4z/(1+z)^2$ and $\dd s/s=w\,\dd z/z$, the change of variable in a
formal residue gives
\[
 4^n[s^n]\frac{m}{w}=[z^n](1+z)^{2n}m(z).
\]
This proves the formula.
\end{proof}

\subsection{The projected zero measure}

Pairing conjugate zero angles in the preceding proof gives on every
torus
\[
 \frac{m_G}{w}=\int_{[0,1]}\frac{\dd\mu_{G,p}(x)}{1-sx},\qquad
 \mu_{G,p}=\frac1{|V|}\sum_j\delta_{\cos^2(\theta_j/2)} .
\]
All moments stabilise individually. Uniqueness on $[0,1]$ by polynomial
approximation proves weak convergence to $\mu_p$ and
\begin{equation}\label{eq:stieltjes}
 \frac m w=\int_{[0,1]}\frac{\dd\mu_p(x)}{1-sx},\qquad
 A_n(p)=\int x^n\dd\mu_p(x),\qquad
 \lim_n A_n(p)^{1/n}=R(p).
\end{equation}
Thus $A_n$ is nonincreasing in $n$. The largest support point gives the
radius $1/R$ in $s$. The series with nonnegative coefficients has a
singularity at that positive radius when $R>0$. For $0<R<1$ the local
map $s=\sech^2 h$ has nonvanishing derivative at $h=i\Ang$, and
$\tanh(i\Ang)\ne0$. The singularity transfers to the pressure there.
For $p=0$ one has $R=0$. For $p>0$ positivity of $R$ also follows from
$A_1=(1-t^d)/2$. The definition via the limiting measure suffices here.
For the relation with the first zero in a volume limit see
Jiang and Newman \cite{JN}.

\section{Positive thermal coefficients at fixed degree}\label{sec:positive}

Let $G$ now be a finite simple graph with independent couplings
$K_e\ge0$ and common field $h$. Write $p_e=1-t_e=1-e^{-2K_e}$. For an
edge $e=ab$, which may be marked at zero coupling, put
\[
 A_i^G=\frac{\av{\sigma_i}}w,\qquad L^G_{ab}=1-\av{\sigma_a\sigma_b},
 \qquad P_G=\frac{Z_G}{(2\cosh h)^{|V|}e^{\sum_e K_e}},\qquad
 R_D^G=\frac{P_{G-D}}{P_G}.
\]
Here $G-D$ deletes vertices and $G-e$ will delete a single edge.
These functions have power series at $s=0$ with respective constant terms
$1,0,1,1$.

Call a polynomial \emph{admissible at order $n$} if it is a nonnegative
rational combination of
\begin{equation}\label{eq:budget}
  \prod_{e}p_e^{a_e}t_e^{b_e},
 \qquad a_e+b_e\le r_x+r_y\ (e=xy),\qquad
 \sum_{x\in V}r_x\le n .
\end{equation}
The exponents and $r_x$ are nonnegative integers and may differ from
term to term. For a marked edge one may require one place to be left
free, meaning $a_e+b_e+1\le r_x+r_y$ there. Equalities of polynomials
here and below are subject to $t_e=1-p_e$.

\begin{theorem}[Hou's bond-polynomial theorem, in Bernstein coordinates {\cite{Hou}}]\label{th:budget}
At any order $n\ge1$ the coefficients $[s^n]A_i^G$ and $[s^n]R_D^G$
are admissible and have $\sum_e a_e\ge n$ in the representation.
Moreover
\[
       [s^n]\partial_{p_e} A_i^G,\qquad [s^n]L^G_{ab}/t_e
\]
are admissible with one place free at $e=ab$ and with
$\sum_f a_f\ge n-1$.
\end{theorem}

In particular each edge has degree at most $n$, and all edges together
have degree at most $n\Delta$ for maximum degree $\Delta$. If edges of
a given colour $c$ share a common variable and each vertex meets at most
$\Delta_c$ such edges, the corresponding degree is at most $n\Delta_c$.
The derivative in that variable has a free place in that colour.
For an anisotropic cubic lattice the three degrees can be taken to be
$2n,2n,2n$.

\paragraph{Translation of Hou's theorem.}
In the notation of \cite{Hou}, write $q_e=t_e$, $u_e=p_e/t_e$ and
$s_e=r_x+r_y$ for $e=xy$. The terms there contain
$\prod_e q_e^{s_e}u_e^{k_e}=\prod_e p_e^{k_e}t_e^{s_e-k_e}$
with $\sum_x r_x=n$. For the marked quantities $B_{i;e}$ and $L_e$
one has $k_e\le s_e-1$. Division by $2t_e$ and $t_e$, respectively,
gives the two marked quantities above. Conversely, multiply these
quantities back, increase the $r_x$ to sum to $n$ if necessary, and
insert powers of $p_e+t_e=1$ to fill each edge degree to $s_e$.
The lower bounds on open factors are preserved. Thus the assertions
used here are equivalent to the corresponding parts of Hou's theorem.
We include the proof, using a radial integration step, to make the
coefficient comparisons below self-contained.

\subsection{The replica identity}

Suppress $G$ in the notation. For $i,a\in D$ and independent fair signs
$\epsilon_x$ put
\begin{align}
 W_D(i,a)&=\prod_{f:f\cap D\ne\varnothing} t_f\
 \E_\epsilon\left[\epsilon_i\epsilon_a
 \sum_{\substack{B\subseteq E(D)\\(D,B)\ {\rm connected}}}
 \prod_{xy\in B}\big(e^{2K_{xy}\epsilon_x\epsilon_y}-1\big)\right],
 \label{eq:weight}\\
 V_D(i,a)&=2(s/2)^{|D|}R_D^2 W_D(i,a).\notag
\end{align}
A singleton uses the empty set of selected edges. The component formula of
Hou \cite{Hou}, also in \cite[Section 4]{Hub}, uses a replica
expansion related to \cite{CJN}. It reads
\begin{align}
 \partial_{K_e} A_i
    &=\sum_{D\ni i,a,\ b\notin D} V_D(i,a) A_b^{G-D}
          +(a\leftrightarrow b),\label{eq:replica}\\
 2s\partial_s L_{ab}&=\sum_i \partial_{K_e} A_i.
 \label{eq:maxwell}
\end{align}

For completeness, the covariance in the first derivative is the expectation
in two independent replicas of
$(\sigma_i-\sigma'_i)(\sigma_a\sigma_b-\sigma'_a\sigma'_b)/(2w)$.
At a site where the replicas disagree write the spins as
$(\epsilon_x,-\epsilon_x)$. For each bond between two such sites expand
its product weight as one plus the difference from one. Take the component
of $i$ in the selected bonds. Exactly one endpoint of $e$ has to be
a disagreement, and flipping all the signs of the component shows that
this endpoint belongs to it. If that endpoint is $a$, the remaining
insertion is $(\sigma_b+\sigma'_b)/2$, automatically zero for a
disagreement at $b$. Edges leaving the component either have product
weight one or have the unselected unit term. This leaves two unrestricted
replicas on $G-D$. Normalising gives $s/2$ per vertex and $t_f$ per
incident edge, yielding \eqref{eq:replica}. In particular $D$ is defined
using \emph{selected bonds}. Replacing it by the full geometric component
of the disagreement set would change the formula.
Equality \eqref{eq:maxwell} follows from mixed differentiation and
$\partial_h s=-2sw$.

\subsection{Proof of the edge degrees}

\begin{proof}[Proof of Theorem~\ref{th:budget}]
For every selected edge $f=xy$ use the polynomial identity
\begin{equation}\label{eq:edge}
 t_f(e^{2K_f\epsilon_x\epsilon_y}-1)
  =\tfrac12\big(p_f^2+\epsilon_x\epsilon_y\,p_f(1+t_f)\big).
\end{equation}
Averaging the signs imposes parity conditions, leaving only nonnegative
weights. A selected edge costs at most two places and supplies at least
one factor $p_f$. An unselected incident edge costs just one place.
Thus the weight $W_D$ uses $r_x=\one_{\{x\in D\}}$ and supplies at least
$|D|-1$ open factors. In \eqref{eq:replica} the marked edge leaves $D$
and supplies a factor $t_e$. Changing the derivative to
$\partial_{p_e}=(2t_e)^{-1}\partial_{K_e}$ frees precisely this place.

Induct on field order on all finite graphs simultaneously. The factors
$R_D,R_D,A_b^{G-D}$ in \eqref{eq:replica} have total order $n-|D|$
at most $n-1$. The budgets add under multiplication and so do the
lower bounds on the number of open factors. This proves the derivative
assertion. Equation \eqref{eq:maxwell} then gives
\[
        [s^n]L_{ab}/t_e=\frac1n\sum_i[s^n]\partial_{p_e} A_i.
\]
At zero couplings $A_i=1$. Recover $[s^n]A_i$ by integrating the
derivatives along $\lambda\boldsymbol p$, $0\le\lambda\le1$, with
multipliers $p_e$. The latter fill the free places. Expand
$1-\lambda p_f=(1-\lambda)+\lambda t_f$ before integration. All the
integrals are nonnegative rationals and respect the degree bounds.

Finally delete all edges meeting $D$ in any order. In the current graph
the ratio for a deletion is
\begin{equation}\label{eq:delete}
       \frac{P_{G-e}}{P_G}=1+\frac{p_e}{2t_e}L_{ab}^G,
\end{equation}
since the normalised bond weight is $1$ for agreement and $t_e$ otherwise.
Isolated vertices have normalised partition function one. The product of
the deletion ratios gives $R_D$, including its order $n$ using the
assertion for $L_{ab}/t_e$ just proved. This closes the induction.
Polynomial identities obtained with $t_e>0$ extend to the endpoints.
\end{proof}

\subsection{An edge-addition recurrence}

We spell out the bond update used in Hou's growth construction
\cite{Hou}, with a derivative evaluated at a missing edge.

This version can be used to construct the positive representation. If
$H=G-e$, define $D_{i;e}^H$ by evaluating
$\tfrac12\partial_{K_e}A_i^{H+e}$ in \eqref{eq:replica} at $K_e=0$.
Only quantities on $H$ and its subgraphs enter this formula. We have
\begin{align}
 [s^n]L^H_{ab}&=\frac1n\sum_i [s^n]D_{i;e}^H,\quad n\ge1,\label{eq:unmarked}\\
 \frac{P_G}{P_H}&=1-\frac{p_e}2L^H_{ab},&
 A_i^G&=A_i^H+\frac{p_e D_{i;e}^H}{1-p_eL^H_{ab}/2},&
 L_{ab}^G&=\frac{t_e L^H_{ab}}{1-p_e L^H_{ab}/2}.\label{eq:insert}
\end{align}
Indeed the new weight multiplier is
$1-p_e\one_{\{\sigma_a\ne\sigma_b\}}$. In the middle quotient, subtract
$A_i^H$ first. The numerator is linear in $p_e$ and vanishes at zero,
so the derivative there identifies its coefficient.
Equation \eqref{eq:unmarked} is \eqref{eq:maxwell} at zero bond strength.

To compute the deletion ratios in $H$, delete edges one at a time using
the first ratio in \eqref{eq:insert} inverted on a smaller graph.
For the missing-edge $L^H_{ab}$ one uses \eqref{eq:unmarked} and
\eqref{eq:replica} with these ratios. In \eqref{eq:replica} a nonempty
set is deleted and at least one field order is spent. To compute $A_i^G$
one may start with $i$ isolated and add its incident edges.
All geometric expansions have inner series with zero constant term.
Truncating at any specified field order therefore gives a finite
recurrence. Its number of subgraphs is allowed to grow with the order.

\section{Integer thresholds for the pressure}\label{sec:thresholdproof}

\subsection{Bernstein coefficients}

For a polynomial of degree at most $D$ write
\[
 F(p)=\sum_{j=0}^D \binom Dj b_j p^j(1-p)^{D-j}.
\]
Nonnegative combinations of $p^a(1-p)^b$ with $a+b\le D$ give
nonnegative $b_j$ by inserting $(p+(1-p))^{D-a-b}$. Also
\[
 F'(p)=D\sum_{j=0}^{D-1}\binom{D-1}j(b_{j+1}-b_j)p^j(1-p)^{D-1-j}.
\]
The multivariable version applies coordinate by coordinate. In particular
Theorem~\ref{th:budget} makes the Bernstein coefficients of
$[s^n] A_i^G$ increasing in each coordinate at degrees $n$ per edge,
or at degrees $n\Delta_c$ for the grouped variables.
On setting all couplings equal on a sufficiently large cubic torus,
the normalised coefficients of $H_n$ at degree $dn$ are precisely
$b_{n,j}$ in \eqref{eq:defineb}. At $p=0$ the independent spins give
$A_n(0)=0$ for $n\ge1$. At $p=1$ the constant configurations give
$m_G=\tanh(|V|h)=1+O(z^{|V|})$ and $A_n(1)=\beta_n$ when $|V|>n$.
Consequently
\begin{equation}\label{eq:row}
 0=b_{n,0}\le b_{n,1}\le\cdots\le b_{n,dn}=1,\qquad
 b_{n,j}=0\ (j<n),\qquad b_{n,j}=1\ (dn-j<d).
\end{equation}
The lower range uses the count of open factors. For the upper range,
each nonempty finite set has at least two boundary edges in each
coordinate direction. Hence $c_\ell(t)$ is divisible by $t^d$ by
\eqref{eq:strong}. Use \eqref{eq:Cexplicit}. This proves the existence
of $J_n$ and $H_n=\Pp(U_n\ge J_n)$. The precise positive supports
will follow in Section~\ref{sec:concat}.

\subsection{Integration and boundary values}

The positive-field magnetisation is
\begin{equation}\label{eq:mag}
 m(K,h)=\sqrt{1-s}\sum_{n\ge0}\beta_n s^n H_n(p),\qquad H_0=1 .
\end{equation}
Termwise differentiation of \eqref{eq:pressure} at positive field gives
\eqref{eq:mag}, since $\sum\beta_n s^n=(1-s)^{-1/2}$.
Subtracting $dK/2+h$ and letting $h\to\infty$ fixes the integration
constant. For instance the all-positive configuration and the free
choices of negative sites bound the residual between $0$ and
$\log(1+z)$. The Wallis bound $\beta_n\le1/\sqrt{\pi n}$ gives the
asserted pressure remainder by integral comparison. The convergence
is uniform including $h=0$ and spin flip treats negative $h$. At $K=0$
the result reduces to $\log(2\cosh h)$, and at fixed $h$ the residual
tends to zero as $K\to\infty$.

There is a useful cancellation in the zero-field limit. Each pressure
term in the sum is even and differentiable there, but the tail need
not be differentiable term by term. In fact the derivative on the
positive side of the limit is $M(p)$, whereas each positive-side derivative of the displayed finite truncation equals one. Formula \eqref{eq:mag} keeps precisely the part involved
in this cancellation.

\subsection{Removing the field average at a fixed temperature}\label{sec:taub}

If $M=0$, choose $s=e^{-1/n}$ in \eqref{eq:stieltjes}. Monotonicity in
the order gives $n A_n\le C m(K,h)\sqrt n=o(\sqrt n)$. If $M>0$, the
measures
\[
       \rho_n=n^{-1/2}\sum_{l\ge0}A_l(p)\delta_{l/n}
\]
have Laplace transforms converging to $M/\sqrt v$ at every $v>0$, again
by taking $s=e^{-v/n}$. This implies convergence on compact intervals to
$M\,\dd x/\sqrt{\pi x}$. Indeed, multiply by $e^{-x}$, push forward
by $x\mapsto e^{-x}\in[0,1]$ and use convergence of every nonnegative
integer moment, including mass. Approximation by polynomials suffices.
Averages on $[1-\eps,1]$ and $[1,1+\eps]$ bound $\sqrt n A_n$ on
opposite sides, up to factors tending to one, by monotonicity of $A_l$.
Letting $\eps\downarrow0$ gives $H_n(p)\to M(p)$ in either case.

The curve $M$ is increasing and right-continuous, being the infimum
over positive fields of the continuous increasing functions $m(K,h)$
in the coupling. For fixed $p$ and $\eps>0$ with $p\pm\eps\in(0,1)$,
binomial concentration gives
\[
 H_n(p-\eps)-o(1)\le \Pp(J_n/(dn)\le p)\le H_n(p+\eps)+o(1).
\]
This proves the weak limit at the continuity points, including the
endpoint conventions by support or one-sided approximation. Thus
$\pc=\inf\supp(dM)$. This argument uses no regularity of the density
of a limiting temperature law.

\section{Exact concatenation from one deleted bond}\label{sec:concat}

Here $\succeq$ means coefficientwise inequality of polynomials in $u$.
We first identify a physical observable that gives the second array.
On the torus let $g=\av{\sigma_a\sigma_b}$ for an arbitrary nearest
neighbour pair. In the infinite lattice take its positive-field limit.
For $n\ge1$ set
\[
     T_n(p)=[s^n]\frac{p}{2t}(1-g),\qquad T_0=1.
\]
The series near $s=0$ is understood through coefficient stabilisation.
Since $\partial_K\Pi=dg/2$ and $\partial_K p=2t$, mixed differentiation
gives
\begin{equation}\label{eq:T}
    T_n(p)=\frac{p}{dn}A_n'(p),\qquad
    4^n(1+u)^{dn}T_n(p)=E_n(u),\qquad n\ge1 .
\end{equation}
Equivalently, do this on each finite torus, then stabilise. The
coefficient form is
\begin{equation}\label{eq:mass}
 E_{n,j}=\binom{2n}{n}\binom{dn}{j}\frac{j}{dn}\,
                  (b_{n,j}-b_{n,j-1}).
\end{equation}
This follows either by differentiating the Bernstein representation
or by $p\partial_p=u(1+u)\partial_u$.
Thus $0\preceq E_n\preceq C_n$.
For integrality use the negative-set expansion on the torus.
The numerator for $(1-g)/2$ counts configurations with disagreement
across $ab$ and contains $t$. The denominator starts at one.
Consequently the $z$ coefficients of $p(1-g)/(2t)$ are in $\Z[t]$.
Putting $r=s/4$, the inverse $z=r(1+z)^2$ has integral coefficients
by recursion. Now $4^nT_n$ is an integer polynomial of degree at most
$dn$ by \eqref{eq:T}. Its homogenisation gives $E_{n,j}\in\Z$.

\begin{proposition}[Two ways to join rows]\label{prop:join}
For $n,m\ge0$ and, in the second display, $n\ge1$, one has
\begin{align}
 E_{n+m}(u)&\succeq E_n(u)E_m(u),\label{eq:super}\\
 nE_n(u)&\succeq\sum_{b=1}^n C_{n-b}(u)E_b(u)
                      \succeq 2u C_{n-1}(u).\label{eq:bridge}
\end{align}
\end{proposition}

\begin{proof}
On a large torus fix an edge $e=ab$, delete it to form $H=G-e$, and
make the substitution $p=u/(1+u)$, $s=4(1+u)^d y$. Equations
\eqref{eq:delete} and \eqref{eq:insert} give the formal identity
\begin{equation}\label{eq:renew}
 \mathcal E(y,u)=\sum_{n\ge0}E_n(u)y^n=\frac1{1-\cF(y,u)},\qquad
              \cF(y,u)=\frac p2 L^H_{ab}(s).
\end{equation}
For the infinite lattice read this equality at every fixed order after
stabilisation. The coefficients of $\cF$ are nonnegative. Indeed, mark
$e$ at $p_e=0$ in the original graph, so $t_e=1$. At order $n$ the
budget for $L^H_{ab}$ uses at most $dn-1$ places in the remaining
variables. Multiplication by $p$ and the substitution above leave
nonnegative coefficients. They are integers since
$\cF=1-1/\mathcal E$. All blocks in $\cF$ have positive $y$ degree.

View $[y^m u^j]\cF$ as the number of types of block of length $m$
and mark $j$. Then $\mathcal E$ counts finite words of blocks by
total length and total mark. Concatenating two words of lengths
$n$ and $m$ is injective because the cut at length $n$ is unique.
All splittings of the mark can be included at once. This proves
\eqref{eq:super}.

For the second assertion, keep just the $d$ edges incident to a fixed
root $i$ in $\partial_p A_i$. For $e=ib$ we have the exact identity
\[
     \partial_{K_e} A_i=A_b-A_i\av{\sigma_i\sigma_b}
                      =A_i(1-g).
\]
The derivative is in one independent edge variable. The last equality
uses transitivity after the couplings are set equal. The omitted
derivatives are nonnegative in the Bernstein basis of degree $dn-1$
at order $n$ by Theorem~\ref{th:budget}. Thus
\[
 p\partial_p A_i-d A_i\frac{p}{2t}(1-g)
\]
has nonnegative Bernstein coefficients of degree $dn$ at order $n$.
Apply \eqref{eq:T} and substitute $s=4(1+u)^d y$ \emph{after}
differentiation. This proves the first inequality of \eqref{eq:bridge}.
The second uses $E_1(u)=2u$.
\end{proof}

Starting with $C_0=1$, \eqref{eq:bridge} and $C_n\succeq E_n$ give
$C_{n,n}>0$ by induction. Hence $C_{n,j}>0$ throughout $n\le j\le dn$
by \eqref{eq:row}. Shifting by one in \eqref{eq:bridge} gives the full
positive range of $E$ claimed in Theorem~\ref{th:threshold}. Its zeros
outside this range follow from \eqref{eq:row} and \eqref{eq:mass}.
This completes that theorem.

A useful consequence for fixed $0<p<1$ is
\begin{equation}\label{eq:radiuscomparison}
 \frac{p(1-p)^{d-1}}{2n} A_{n-1}(p)\ \le\ T_n(p)\ \le\ A_n(p).
\end{equation}
Thus $T_n(p)^{1/n}\to R(p)$ at every such $p$. In particular a thermal
derivative cannot remove the exponential rate of the field coefficients.
The limit of $n^{-1}\log E_n(e^v)$ is $\cP(v)$, so
\eqref{eq:super} proves the first supremum in \eqref{eq:intsup}.
For the second, a largest term of $E_n(e^v)$ is at least
$E_n(e^v)/(dn+1)$, and every individual term is bounded by the row sum.

\begin{remark}[The boundary of the renewal series]\label{rm:defect}
At $y=e^{-\cP(v)}$ the sum of the block weights in \eqref{eq:renew}
is at most one. Indeed at every smaller positive $y$ the word series
converges by \eqref{eq:radiuscomparison}, so the geometric sum forces
$\cF(y,e^v)<1$. Take the increasing limit. Where $R(p)=1$ the endpoint corresponds
to $s=1$, and the sum is at most $p/2$ by $0\le L^H_{ab}\le1$ at
real positive fields. To see this directly, use the positive expansion
on finite graphs, bound each partial sum, stabilise and let $s\uparrow1$.
Thus a criterion requiring total block weight one would fail even at
criticality. Long blocks can retain a singularity of their own.
\end{remark}

\section{From finite concave envelopes to individual entries}\label{sec:envelope}

This step controls integer positions with no smoothness hypotheses on
$\cP$. We record the intermediate estimates since the existence of a
limiting logarithmic generating function alone does not provide a local
large deviation estimate.

\subsection{An equal-weight moment estimate}

\begin{lemma}\label{lem:quadrature}
For $n\ge1$ and all $p\in[0,1]$,
\begin{equation}\label{eq:quadrature}
           (32n)^{-3}R(p)^n\le A_n(p)\le R(p)^n.
\end{equation}
\end{lemma}
\begin{proof}
Take a torus of side $8n+8$ so that the moments of orders $n$ and
$2n$ agree with the infinite lattice. Its zero measure is an equal-weight
measure on $(8n+8)^3$ points counted with multiplicity. For nonnegative
numbers the sum of squares is at most the square of the sum. Applying
this to the $n$th powers of the points gives
$A_{2n}\le(8n+8)^3 A_n^2$. For $p>0$ iterate at orders $2^l n$,
take logarithms and pass to the root limit in \eqref{eq:stieltjes} to get
\[
 n\log R-\log A_n\le 3\sum_{l\ge0}2^{-l-1}
                        \log(8\cdot2^l n+8)\le3\log(32 n).
\]
The reverse bound is immediate from the support, and $p=0$ is direct.
The same argument works for any positive quadrature with a polynomial
lower bound on the size of an atom of the quadrature (uniformly over all its nodes).
\end{proof}

Write $a=1/d$, and let $S_n$ be the least concave majorant of the
points $(j/(dn),n^{-1}\log C_{n,j})$ for $n\le j\le dn$. It is
piecewise affine and defined on all of $[a,1]$. For
$P_n(v)=n^{-1}\max_j(\log C_{n,j}+jv)$, Lemma~\ref{lem:quadrature}
and the row length yield
\begin{equation}\label{eq:envelope}
  P_n(v)\le\cP(v)\le P_n(v)+
                \frac{3\log(32n)+\log(dn+1)}n\quad(v\in\mathbb R).
\end{equation}
Indeed $\sum_j C_{n,j}e^{jv}=4^n(1+e^v)^{dn}A_n(p)$ with
$p=e^v/(1+e^v)$. In particular $\cP$ is convex.
The concave majorant is given by
$S_n(q)=\inf_v(P_n(v)-dqv)$, as one sees by supporting each line
segment, with endpoint limits allowed. Taking infima gives
\begin{equation}\label{eq:Sn}
 0\le S(q)-S_n(q)\le C\log(2n)/n,\qquad
 \cP(v)=\max_{a\le q\le1}\{S(q)+dqv\}.
\end{equation}
For the second equality, pass to the limit in the corresponding formula
for the finite upper polygon. Thus $S$ is finite, continuous and concave
on the closed interval. We have
\begin{equation}\label{eq:Sbounds}
 S(1)=\log4,\qquad S(q)\le\log4+d\HH(q),\qquad
 E_{n,j}\le C_{n,j}\le e^{nS(j/(dn))}
\end{equation}
in the indicated range. The endpoint uses
$C_{n,dn}=\binom{2n}n$, and the entropy bound follows from $R\le1$ by
minimising the elementary part of \eqref{eq:rate}.

\subsection{A rounding lemma}

The next lemma is independent of statistical mechanics. It retains an
exact integer constraint when only the concave majorants are controlled.

\begin{lemma}[One residual length]\label{lem:halving}
Let $d\ge2$ be an integer. Suppose $C_{m,k}>0$ for every integer
$m\ge1$ and $m\le k\le dm$, and that the corresponding upper
polygons $S_m$ obey $0\le S-S_m\le C\log(2m)/m$ for a finite concave
$S$. For integers $N\ge1$, $N\le k\le dN$ there are $B\le1+\lceil\log_2 N\rceil$
positive lengths $m_i$ and integer marks $l_i\in[m_i,dm_i]$ with
\begin{equation}\label{eq:round}
 \sum_i m_i=N,\qquad \sum_i l_i=k,\qquad
 \sum_i\log C_{m_i,l_i}\ge N S\left(\frac{k}{dN}\right)
                                      -C_1\log^2(2N).
\end{equation}
\end{lemma}
\begin{proof}
Length one costs a bounded amount. For $N\ge2$ put
$m=\lfloor N/2\rfloor$, $q=k/(dN)$. Choose a segment of the upper
polygon $S_m$ containing $q$. Write
\[
 (q,S_m(q))=\lambda(q_1,w_1)+(1-\lambda)(q_2,w_2),\qquad
 q_i=\frac{l_i}{dm},\quad w_i=\frac{\log C_{m,l_i}}m .
\]
We may take $\lambda\ge1/2$ by relabelling, and a single contact point
may be repeated. Commit length $m$ and mark $l_1$.
The residual length $N'=N-m$ and mark $k'=k-l_1$ are integers.
Their slope $q'=k'/(dN')$ is a convex combination of $q_1,q_2$ with
weights $(N\lambda-m)/N'$ and $N(1-\lambda)/N'$. Both are nonnegative.
Hence
\[
 \log C_{m,l_1}+N'S(q')\ge NS_m(q)
        \ge NS(q)-C(N/m)\log(2m).
\]
Only the residual length $\lceil N/2\rceil$ has to be processed again.
Iterating gives the asserted number of pieces and the squared logarithm.
\end{proof}

\subsection{The cost of the change of array}

\begin{proof}[Proof of \eqref{eq:entropy}]
The upper bounds are in \eqref{eq:Sbounds}. For large $n$ reserve
$b=1+\lceil\log_2 n\rceil$ places. First take
\[
    n\le j\le j_0=dn-(d-1)b,\qquad N=n-b,\qquad k=j-b.
\]
These choices ensure $N\le k\le dN$. Apply Lemma~\ref{lem:halving}.
Every piece contributes an entry
$E_{m_i+1,l_i+1}\ge 2 C_{m_i,l_i}/(m_i+1)$ by \eqref{eq:bridge}.
Include $b-B$ additional entries $E_{1,1}=2$. The sum of their
lengths is $n$, and their marks add to $j$. By \eqref{eq:super},
\begin{equation}\label{eq:pieces}
       \log C_{n,j}\ge\log E_{n,j}\ge
        (n-b)S\left(\frac{j-b}{d(n-b)}\right)-C_2\log^2(2n).
\end{equation}
Here $\sum_i\log(m_i+1)=O(\log^2(2n))$.

To compare the arguments, set $q=j/(dn)$,
$q'=(j-b)/(d(n-b))$. We have $q'-q=(q-a)b/(n-b)\ge0$.
Concavity between $q$ and $1$, followed by \eqref{eq:Sbounds}, gives
\begin{align}
 nS(q)-(n-b)S(q')
 &\le b S(q)+b(q-a)\frac{S(q)-\log4}{1-q}\notag\\
 &\le C_3 b(1+|\log(1-q)|)\le C_4 b\log(2n).
 \label{eq:shift}
\end{align}
The comparison requires no bound on the derivative at $a$. This proves
the claim through $j_0$.

For the last few ranks use $S(q)\ge\log4-C_5(1-q)$, which follows from
the chord joining the endpoints. At $j_0$ the lower estimate just proved
gives $\log C_{n,j_0}\ge n\log4-C_6\log^2(2n)$, and
$\log\binom{dn}{j_0}=O(\log^2(2n))$. Thus
$b_{n,j_0}\ge\exp(-C_7\log^2(2n))$. This lower bound holds for
all $j\ge j_0$ by monotonicity. For $0\le k\le D$,
\begin{equation}\label{eq:type}
 (D+1)^{-1}e^{D\HH(k/D)}\le\binom Dk\le e^{D\HH(k/D)}
\end{equation}
by evaluating the binomial mass at its mode for parameter $k/D$.
Equations \eqref{eq:defineb}, \eqref{eq:type} and \eqref{eq:Sbounds}
give the claim for $C$ on its entire range. Finally
$E_{n,j}\ge 2 C_{n-1,j-1}/n$ and \eqref{eq:shift} with $b=1$ give the
same claim on every positive position of $E$ for $n\ge2$.
Increasing the constant covers the finitely many small rows.
\end{proof}

It follows from \eqref{eq:mass}, \eqref{eq:type} and $j/(dn)\ge1/d$
on the support that the two probability estimates of
Theorem~\ref{th:localrate} hold uniformly. This also yields the ordinary
large deviation upper and lower bounds with speed $n$ and rate $I$,
extended by $+\infty$ off $[a,1]$. For a closed set, bound the sum by
the largest term times $dn+1$. In an open set use individual ranks
approaching an interior point and then continuity at the endpoints.
In particular the estimates hold with vanishing relative error on the
logarithmic scale along any ranks where
$nI(j/(dn))/\log^2(2n)\to\infty$.

\subsection{A primitive cycle product for the bulk pressure}\label{sec:product}

Let $\mu_{\rm ar}$ denote the arithmetic M\"obius function. Define
\begin{equation}\label{eq:Dcycle}
       D_{n,j}=\frac1{2n}\sum_{k\mid\gcd(n,j)}
                     \mu_{\rm ar}(k) C_{n/k,j/k}.
\end{equation}
Here cycles will consist of letters supplied by edge additions. There
is no identification with geometric simple cycles on the lattice.
For comparison, Kac--Ward theory uses graph zeta functions built from
oriented walks \cite{AW}. The counting step below is the classical
primitive-word argument behind the Witt transform \cite{Moree}.
The issue for the pressure is to obtain an integral alphabet
\emph{after} dividing by volume.

\begin{theorem}[Primitive cycles]\label{th:product}
The entries $D_{n,j}$ are nonnegative integers. For the entire
real physical range we have
\begin{equation}\label{eq:product}
 \boxed{\displaystyle
 \frac{\exp(\Pi(K,h)-dK/2)}{2\cosh h}
   =\prod_{n\ge1}\prod_{j=n}^{dn}
             \left(1-(s/4)^n p^j(1-p)^{dn-j}\right)^{D_{n,j}}.}
\end{equation}
The tail in the logarithm past primitive length $N$ is bounded in
absolute value by $s^{N+1}/\sqrt{\pi N}$. Uniformly for $n\le j\le dn$
one has $2nD_{n,j}=C_{n,j}(1+O(e^{-c n}))$ for some $c>0$.
\end{theorem}

\begin{proof}
Order the positive-coordinate bonds $(x,x+e_i)$ by the lexicographic
order of $(x_1,x_2,x_3,i)$. Use its restriction to a finite free cube
and add the bonds one at a time. In the variables $y,u$ of
\eqref{eq:renew}, each ratio of normalised partition functions is
$1-F^{(e)}$, where $F^{(e)}=pL^H_{ab}/2$ for the graph $H$ present
just before adding $e=ab$. Nonnegativity follows by marking $e$ at
zero coupling as in \eqref{eq:renew}. For integrality, on $H$ itself
write $L^H_{ab}/2$ as the ratio of the negative-set sum restricted to
disagreement across $a,b$ to the unrestricted sum. The denominator has
constant coefficient one in $z$. The numerator has constant coefficient
zero. Thus division and $z=(s/4)(1+z)^2$ give integral coefficients
in $t$ at every order in $s/4$. Multiplication by $p$ preserves them.
The marked-edge degree bound in $H+e$ gives degree at most $dn$
after this multiplication. Substituting $t=(1+u)^{-1}$ and multiplying
by $(1+u)^{dn}$ therefore gives integer polynomials for $[y^n]F^{(e)}$.
At any fixed order $n$ only a neighbourhood of radius
$O(n)$ is involved by Lemma~\ref{lem:local}. Since the order of bonds is
translation invariant, away from the boundary these coefficients depend
only on $i$. Write $F_i$ for the resulting three series.

The number of boundary bonds relevant to fixed order is of surface
order. Their coefficients are bounded at that order because only
finitely many neighbourhoods can occur. Each direction has asymptotically
one bond per site. Taking the negative logarithm divided by the volume
and passing to the limit coefficientwise gives
\begin{equation}\label{eq:productlog}
 \sum_{n\ge1,j}\frac{C_{n,j}}{2n} y^n u^j
                  =-\sum_{i=1}^3\log(1-F_i).
\end{equation}
For the left side, differentiate the finite normalised logarithm in
$s$ and use the spatial average of the site coefficients in
Lemma~\ref{lem:local}. In particular the volume division has disappeared
on the right \emph{before} counting cycles.

For each $i$ take a separate alphabet having $[y^n u^j]F_i$ letters
of length $n$ and mark $j$. In $\sum_{r\ge1}F_i^r/r$, words of $r$
letters carry a factor $1/r$. Each word is a power of a shortest word.
If the latter has $l$ letters, its $k$th power has $l$ distinct cyclic
rotations and $kl$ letters. Thus each class of primitive words under
cyclic rotation contributes $1/k$ for its $k$th power. Let $d_{n,j}$
count these primitive classes of total length $n$ and mark $j$, summed
over the three alphabets. Then
\[
       C_{n,j}/(2n)=\sum_{k\mid\gcd(n,j)}d_{n/k,j/k}/k .
\]
Inversion gives $d_{n,j}=D_{n,j}$. Exponentiating
\eqref{eq:productlog} gives \eqref{eq:product} since
$y^n u^j=(s/4)^n p^j(1-p)^{dn-j}$. At real parameters the logarithmic
sums have nonnegative terms after sign reversal. Every repetition of
a word of length exceeding $N$ still exceeds $N$, so the bound follows
from $\sum_{n>N} A_n s^n/(2n)\le\sum_{n>N}\beta_n s^n/(2n)$.
The same argument with absolute values proves normal convergence inside
\eqref{eq:Reinhardt} below.

Finally $S(1/d)\ge\log2$ by $E_{1,1}=2$ and \eqref{eq:super}, while
$S(1)=\log4$. Thus $S\ge\log2$ by concavity. Terms with $k\ge2$ contribute
\[
    0\le C_{n,j}-2nD_{n,j}
       \le\sum_{\substack{k\mid\gcd(n,j)\\k\ge2}} C_{n/k,j/k}
       \le n\exp\{n S(j/(dn))/2\}.
\]
Equation \eqref{eq:entropy} proves the uniform relative estimate.
\end{proof}

\section{Inversion and the approach to the critical slope}\label{sec:inverse}

\begin{proof}[Completion of Theorem~\ref{th:localrate}]
Substitute $v=\log(p/(1-p))$ in \eqref{eq:Sn} and in the definition
of $S$. The identity
\[
  D(q\Vert p)=\log(1+e^v)-qv-\HH(q)
\]
gives both formulae in \eqref{eq:dual}. Nonnegativity of $I$ follows
from \eqref{eq:Sbounds}. Its monotonicity follows either from the
estimate for $b_{n,j}$ and \eqref{eq:row} by taking fixed slopes, or
directly from the maximum formula. Also $R$ is increasing by the same
Bernstein monotonicity applied to each $A_n$, and it is continuous
inside $(0,1)$ by \eqref{eq:envelope}.

For $p<\pc$, joint analyticity of the pressure near zero field
\cite{Ott} implies $R(p)<1$. Indeed $m/\tanh h$ is even and analytic
there, hence analytic in $1-s=\tanh^2 h$ near zero. The nonnegative
series in \eqref{eq:stieltjes} cannot have radius exactly one. For
$p>\pc$, $M(p)>0$ and \eqref{eq:weak} give $R(p)=1$.
Continuity gives $R(\pc)=1$. We use $1/d<\pc<1$.
For the first inequality, the high-temperature expansion at zero field
bounds susceptibility by a sum over paths with weights
$(\tanh K)^{\rm length}$. Removing a simple path between the sources
leaves an even subgraph, while there are at most $d(d-1)^{k-1}$ such
paths of length $k$. For $(d-1)\tanh K<1$ this bounds the torus
susceptibility uniformly in volume. The finite moment formula gives
$m_G(h)\le \chi_G(0)\tanh h$, so $M=0$ there. Substituting
$\tanh K=p/(2-p)$ gives $\pc\ge2/d$. The strict upper bound follows
by comparison with the ordered square lattice. Now $L(p)=0$ forces
$I(p)=0$ for $\pc\le p<1$, since both terms of the minimum
are nonnegative and $D(q\Vert p)$ vanishes only at $q=p$. Conversely
$I(q)\ge L(q)>0$ for $a\le q<\pc$. At $q=1$ use $S(1)=\log4$.
This proves the theorem.
\end{proof}

\subsection{Contact with the saturated region}

Write $x=\pc-p>0$ and $f(h)=m(\Kc,h)$. We first show
\begin{equation}\label{eq:smallcontact}
  L(p)=o(x^2),\qquad
  \sqrt{1-R(p)}\le C x\, f\big(\sqrt{1-R(p)}\big).
\end{equation}
Let $\chi(p)=\partial_h m(K,0)$ on the disordered side.
We use $\chi(p)\ge c/x$. One proof independent of any critical
exponent is given below in \eqref{eq:chibound}. Equivalently this follows
by integrating the standard inequality $\partial_K\chi\le d\chi^2$
up to divergence. Put $b=\sqrt{1-R(p)}$. For $0<h\le b$,
\begin{equation}\label{eq:chigap}
 \frac{\chi(p)}2\le \int\frac{\dd\mu_p(y)}{1-y+y\tanh^2 h}
          =\frac{m(K,h)}{\tanh h}\le \chi(p).
\end{equation}
Here $\chi=\int(1-y)^{-1}\dd\mu_p(y)$. Taking $h=b$ and increasing
the coupling to $\Kc$ gives the second bound in \eqref{eq:smallcontact}.
Since $f(0+)=0$ by \cite{ADS}, and $b\to0$, it gives the first.
A power estimate $f(h)\le C h^\eta$ yields
$L(p)=O(x^{2/(1-\eta)})$.

\begin{proposition}[Displacement of the optimisers]\label{prop:opt}
Put $\ell(x)=L(\pc-x)$ and $i(x)=I(\pc-x)$.
There are nonnegative $\delta_j(x)=o(x)$ such that
\begin{equation}\label{eq:interlacing}
 \ell(x)\le i(x)\le\ell(x+\delta_1(x)),\qquad
 i(x-\delta_2(x))\le\ell(x)\le i(x).
\end{equation}
If $f(h)=O(h^\eta)$ with $0<\eta<1$, the displacements can be
taken to be $O(x^{1/(1-\eta)})$.
\end{proposition}

\begin{proof}
Take $a<q<\pc$. Since $L$ is nonincreasing, the maximisation for
$I(q)$ in \eqref{eq:dual} may be restricted to $p\le q$.
As $p\downarrow0$ we have $R(p)\ge A_1(p)=(1-(1-p)^d)/2$,
hence $L(p)\le\log(1/p)+O(1)$. The objective tends to $-\infty$
uniformly for $q$ in a compact subinterval of $(a,1)$.
Thus an optimiser $p_q$ exists, and those near $\pc$ stay in a common
compact subinterval of $(0,1)$.

At $q=\pc$ the unique maximiser is $\pc$. Otherwise some $p_0<\pc$
would also give equality. The affine function $S(\pc)+d\pc v$ would
support the convex function $\cP$ at both corresponding values of
$v=\log(p/(1-p))$. It would agree with $\cP$ throughout the interval,
giving $L(p)=dD(\pc\Vert p)$ up to $\pc$ from the left. This has a
strictly positive quadratic coefficient at $\pc$, contradicting
\eqref{eq:smallcontact}. Therefore $p_q\to\pc$ as $q\uparrow\pc$.

The elementary inequality $D(q\Vert p)\ge2(q-p)^2$ follows by
differentiating twice in $q$. Since $I(q)\ge0$,
\[
 0\le q-p_q\le \sqrt{L(p_q)/(2d)}=o(\pc-p_q).
\]
Consequently $q-p_q=o(\pc-q)$, proving the first comparison in
\eqref{eq:interlacing}. In the minimum for $L(p)$ we may choose $q\ge p$
since $I$ is nonincreasing. Then $q-p\le\sqrt{L(p)/(2d)}$, which gives
the other comparison. Inserting the power bound gives the stated rates.
\end{proof}

For each fixed $\lambda>1$ the first comparison eventually yields
$\ell(x)\le i(x)\le\ell(\lambda x)$. Taking logarithms and dividing by
$\log x<0$ gives equality of the lower exponents and of the upper
exponents, even without a limit. If one of the functions is regularly
varying at zero, use both comparisons, monotonicity and then
$\lambda\downarrow1$ to obtain $i(x)\sim\ell(x)$.
Finally $-2\log\cos\Ang\sim\Ang^2$. This proves the first part of
Theorem~\ref{th:critical}, apart from the lower bound on a putative
exponent.

\section{Joint complex temperature and field}\label{sec:complex}

The degree constraint has an analytic consequence for Fisher zeros.
For background on complex interaction parameters on bounded-degree
graphs see \cite{LSS,PRS}. Our comparison uses a real ferromagnet
on the same graph and allows the common field to vary as well.

\begin{theorem}[Complex comparison]\label{th:complex}
On a finite graph let $p_e$ be complex, $t_e=1-p_e$, and define
\[
 \lambda_e=|p_e|+|t_e|,\qquad q_e=|p_e|/\lambda_e,\qquad
 B=\max_i\prod_{e\ni i}\lambda_e .
\]
Let $R_G(\boldsymbol q)$ be the largest projected Lee--Yang point
of the graph at the real parameters $\boldsymbol q$.
At $q_e=1$ the normalised bond enforces equality of its endpoint
spins. The circle theorem extends by a limit, since the fugacity
polynomial stays monic with constant term one. Then
\begin{equation}\label{eq:complex}
        |s|B R_G(\boldsymbol q)<1
                 \quad\Longrightarrow\quad P_G(s;\boldsymbol p)\ne0 .
\end{equation}
For every finite free subgraph of the cubic lattice with $q_e\le q$
one may replace $R_G(\boldsymbol q)$ by $R(q)$.
For the homogeneous lattice the interior of absolute convergence of
the double series $\sum_{n\ge1,j} C_{n,j}y^n u^j/(2n)$ at $u\ne0$ is
precisely
\begin{equation}\label{eq:Reinhardt}
          |y|\exp\{\cP(\log|u|)\}<1 .
\end{equation}
All finite points with $u=0$ are also interior. Here
$y=s/(4(1+u)^d)$ and $u=p/(1-p)$ for physical variables.
\end{theorem}

\begin{proof}
As $\lambda_e\ge1$, each term in \eqref{eq:budget} acquires under
absolute values an extra factor at most
$\prod_i(\prod_{e\ni i}\lambda_e)^{r_i}\le B^n$
relative to evaluation at $\boldsymbol q$. Hence
\[
       |[s^n]A_i^G(\boldsymbol p)|
                \le B^n [s^n] A_i^G(\boldsymbol q).
\]
The normalised $P_G$ is a polynomial in $s$ with constant one.
Indeed it is the expectation of $\prod_e(1-p_e\one_{\{\sigma_x\ne\sigma_y\}})$
under independent spins of mean $w$, hence an even polynomial of $w$
by spin reversal. Logarithmic differentiation and the preceding bound
give the formal identity and estimate
\[
 -\frac{\log P_G(s;\boldsymbol p)}{|V|}
       =\sum_{n\ge1}\frac{s^n}{2n}\bar A_{G,n}(\boldsymbol p),\qquad
 |\bar A_{G,n}(\boldsymbol p)|\le [B R_G(\boldsymbol q)]^n ,
\]
where $\bar A$ averages the site coefficients. The last inequality
is the real torus moment argument applied on an arbitrary finite graph,
with the same pairing of angles. The identity extends through the
indicated disk by exponentiating. This proves \eqref{eq:complex}.
For a finite subgraph, embed it in larger tori with all missing bonds
set to zero. At fixed $n$ increase every real parameter to $q$ by
Theorem~\ref{th:budget} and use stabilisation. Each site coefficient
is at most $A_n(q)$, proving the subgraph comparison by root limits.

The row sum at $|u|$ has $n$th root tending to
$\exp\{\cP(\log |u|)\}$ by \eqref{eq:envelope}. Since all coefficients
are nonnegative, the root test gives exactly the claimed interior.
The limit tends to zero as $|u|\to0$ by \eqref{eq:Sn} and $dq\ge1$
on its maximisation interval. For every real $u>0$, the positive
boundary point in $y$ is a singularity by Pringsheim's theorem.
Analytic continuation at nonreal boundary points remains a separate
question.
\end{proof}

\begin{corollary}\label{cor:sector}
In the homogeneous case put $\lambda=|p|+|1-p|$, $q=|p|/\lambda$.
On compact subsets of $|s|\lambda^d R(q)<1$ all sufficiently large
cubic tori have nonvanishing normalised partition function. The
corresponding pressure has the local holomorphic representation
\begin{equation}\label{eq:complexpressure}
 \Pi(K,h)=\frac d2K+\log(2\cosh h)
                         -\sum_{n\ge1}\frac{s^n}{2n} A_n(p),
\end{equation}
with a local branch of the elementary logarithm and $\cosh h\ne0$.
At zero field write $u=r e^{i\phi}$, $q=r/(1+r)$, $1+u\ne0$.
A sufficient condition is
\begin{equation}\label{eq:sector}
       4q(1-q)\sin^2(\phi/2)<1-R(q)^{2/d}.
\end{equation}
\end{corollary}

\begin{proof}
For a torus of side $l$ take $n=\lfloor(l-5)/4\rfloor\ge1$.
The largest of its projected zeros has mass at least $l^{-3}$.
Locality and \eqref{eq:quadrature} imply
\[
       R_l(q)\le l^{3/n} R(q),\qquad
       R_l(q)\ge (32n)^{-3/n} R(q).
\]
Thus \eqref{eq:complex} applies uniformly on the indicated compact
sets for large $l$. The same geometric bound on the series for the
normalised logarithm justifies passage to the limit coefficient by
coefficient. Finally
$\lambda^{-2}=|1+u|^2/(1+r)^2=1-4q(1-q)\sin^2(\phi/2)$,
which proves \eqref{eq:sector}.
\end{proof}

Near $\pc$ from the disordered side the guaranteed angular half-width
in \eqref{eq:sector} is of order $\Ang(q)$. This provides a lower bound
on a zero-free region. It leaves the actual complex temperature
singularities undetermined.

\section{A thermal differential inequality}\label{sec:thermal}

The next estimate controls how much changing the coupling can alter a
small-field measurement. We give the finite-graph argument, including
its use of real fields of both signs. No assumption of translation
invariance is needed here.
For comparison, Ding, Song and Sun \cite{DSS} and Ho \cite{Ho}
study covariance comparisons under changes of site fields. Here we
couple an odd-function deletion inequality to differentiation in the
bond strength as well as in the field.

\begin{theorem}\label{th:thermal}
On a finite graph with couplings $KJ_{ij}$, $J_{ij}\ge0$, common field
$h>0$ and average magnetisation $m$,
\begin{equation}\label{eq:cubic}
  2(hm_h+K m_K)^3\le -m^2 m_{hh},\qquad
          0\le K\partial_K\log m\le h^{-2/3}.
\end{equation}
For any finite zero-field ferromagnet and any two sites $i,j$, the
matrix with entries $-U_4(i,j,k,l)$ indexed by $k,l$ is positive
semidefinite. Here $U_r$ denotes a joint cumulant of spins.
\end{theorem}

\subsection{A deletion lemma for signed fields}

Consider a family of real $C^1$ odd functions $F_G$ of a field vector
$a$, on all induced subgraphs of a given graph. The empty-graph
function is zero. Write $a=(b,t)$ with $t=a_j$, $D=G-j$ and
$k=(KJ_{ji})_{i\ne j}\ge0$. Suppose for every $j$ and every real $a$
\begin{equation}\label{eq:odd}
 \partial_j F_G(b,t)\ge
        2e^{2t}F_D(b+k)-2e^{-2t}F_D(b-k).
\end{equation}
The functions may have extra parameters consistently restricted on
deletion. If $X,P_1,\ldots,P_r$ are nonnegative vectors and
$\epsilon_l$ independent fair signs, then
\begin{equation}\label{eq:oddresult}
 \E\,\partial_j F_G(X+\textstyle\sum_l\epsilon_lP_l)\ge0,\qquad
 \E\,F_G(X+\textstyle\sum_l\epsilon_lP_l)\ge0.
\end{equation}
The second assertion also holds for independent signs biased towards $+$.

Indeed induct on the number of vertices. Average \eqref{eq:odd}, reverse
all signs in its second term and use oddness. Up to a positive factor
the right side becomes the expectation on $D$ of
\[
       F_D\big(k+\delta X|_D+\textstyle\sum_l\epsilon_l P_l|_D\big)
\]
under the product law tilted by
$\exp(2\delta X_j+2\sum_l\epsilon_lP_{l,j})$ with an extra fair sign
$\delta$ before tilting. The positive prefactor for the normalised
tilt is $4\cosh(2X_j)\prod_l\cosh(2P_{l,j})$.
All bias is towards $+$, so the induction hypothesis applies. This
proves the derivative assertion. Integrate in the direction of $X$ from
zero base field, where the fair-sign average vanishes. Finally decompose
each positively biased sign into a mixture of a deterministic plus sign
and a fair sign, absorbing deterministic terms in the base field. This
closes the induction.

\subsection{Computing the remainders}

Use the unnormalised partition function $Z=Z_G(a)$ and let
$\Gamma_{ij}=\cov_a(\sigma_i,\sigma_j)$, $m_i=\av{\sigma_i}_a$.
A linear statistic in a cumulant or covariance slot denotes contraction
by its coefficients, restricted to the remaining vertices after deletion.
Write $\Delta_j F$ for the left side of \eqref{eq:odd} minus the right side.

For arbitrary real linear spin statistics $X,Y,W$,
\begin{equation}\label{eq:cumrem}
 \frac{\Delta_j(-Z^2 U_3(X,Y,W)/2)}{Z^2}
    =\frac{\Gamma_{jX}\Gamma_{jY}\Gamma_{jW}}{1-m_j^2}.
\end{equation}
To check this, first let all three slots be $Y$. Conditional on
$\sigma_j=\pm1$ put $w_\pm=e^{\pm t} Z_D(b\pm k)$,
$\pi=w_+/(w_++w_-)$, and let $D_1,D_2$ denote the plus-minus differences
of the conditional means and variances of $Y$, including the fixed spin.
Besides the weighted average of the two conditional third cumulants the
third cumulant is
\[
   3\pi(1-\pi)D_1D_2+\pi(1-\pi)(1-2\pi)D_1^3 .
\]
The factor $Z^2\pi(1-\pi)=w_+w_-$ is independent of $t$.
Differentiating the pure conditional terms gives exactly the two deletion
terms. Use $\pi'=2\pi(1-\pi)$, $\Gamma_{jY}=2\pi(1-\pi)D_1$ and
$1-m_j^2=4\pi(1-\pi)$ in the remaining term. Polarisation gives
\eqref{eq:cumrem}. For $X=\sigma_i$, $W=Y$ the remainder is nonnegative
by FKG, even for signed coefficients of $Y$. Apply
\eqref{eq:oddresult} at zero with no signs. The derivative is
$-Z(0)^2 U_4(j,i,Y,Y)/2$, proving the matrix assertion of
Theorem~\ref{th:thermal}.

Now let $Y=\sum_i\sigma_i$ and put
\[
 C_z^*=Z^2\Gamma_{zY},\qquad
 B_z^*=\left(a_z+\frac12\sum_w KJ_{zw}\partial_w\right) C_z^* .
\]
Quantities referring to a removed vertex are zero.
The conditional expansion of $C_z^*$ has pure terms
$w_\pm^2\Gamma^\pm_{zY}$ and a cross term independent of $t$.
If $j=z$, $C_z^*$ itself is independent of $t$.
Thus $\Delta_j C_z^*=0$. For $j\ne z$ the operator defining $B_z^*$
acts on $e^{\pm2t}$ by changing $a_z$ to $a_z\pm KJ_{zj}$, matching
the new field. For $j=z$ differentiation of $a_z$ contributes $C_z^*$.
We get
\begin{equation}\label{eq:linrem}
 \Delta_j\Big(\sum_z B_z^*\Big)= Z^2\Gamma_{jY},\qquad
 \Delta_j\big(Z^2\av{Y}\big)=Z^2(1+m_j^2).
\end{equation}
The second equality follows by splitting off $\sigma_j$, whose
contribution before differentiation is $w_+^2-w_-^2$.

For arbitrary $v\ge0$ the odd function
\[
 F=-\tfrac12 Z^2 U_3(Y,Y,Y)-3v^2\sum_z B_z^*+2v^3 Z^2\av Y
\]
has remainder divided by $Z^2$ at least
\[
       \Gamma_{jY}^3-3v^2\Gamma_{jY}+2v^3
             =(\Gamma_{jY}-v)^2(\Gamma_{jY}+2v)\ge0
\]
by \eqref{eq:cumrem}, \eqref{eq:linrem} and FKG.
Thus $F\ge0$ for $a\ge0$. At common field,
\[
 Z^{-2}\sum_z B_z^*=(h\partial_h+K\partial_K)\av Y .
\]
Indeed $Z^{-2}\partial_w C_z^*=2m_w\Gamma_{zY}+U_3(w,z,Y)$,
and for one unoriented edge $zw$ the two halves sum, after removing
$KJ_{zw}$, to
\[
 m_w\Gamma_{zY}+m_z\Gamma_{wY}+U_3(w,z,Y)
      =\cov(\sigma_z\sigma_w,Y).
\]
Divide $F\ge0$ by $|V|Z^2$, obtaining
\[
 -m_{hh}/2\ \ge\ 3v^2(hm_h+K m_K)-2v^3m.
\]
Choose
$v=(hm_h+K m_K)/m$, which is nonnegative by the ferromagnetic
correlation inequalities. This proves the first inequality of
\eqref{eq:cubic}.

\subsection{The field scale and passage to the lattice}

The finite-graph even entire partition function in $h$ has order one
and purely imaginary zeros. Pairing opposite zeros in the Hadamard
product, including all periodic copies, gives
\[
      m(h)=\frac2{|V|}\sum_{r_j>0}\frac{h}{h^2+r_j^2},
             \qquad Z(i r_j)=0 .
\]
The paired product converges since $\sum r_j^{-2}<\infty$, and
evenness removes the linear exponential factor. For a summand
$g=h/(h^2+r^2)$,
\[
       -h^2 g''/g=6q-8q^2\le9/8,\qquad q=\frac{h^2}{h^2+r^2}.
\]
Combining the inequalities and using $m_h\ge0$ proves the second
part of \eqref{eq:cubic}. In particular
\begin{equation}\label{eq:logthermal}
  0\le\log\frac{m(K_2,h)}{m(K_1,h)}
       \le h^{-2/3}\log(K_2/K_1),\qquad 0<K_1\le K_2 .
\end{equation}
This integrated form passes directly to the lattice. The first inequality
in \eqref{eq:cubic} passes at fixed $h>0$ as well. For example the field
derivatives converge locally by the circle theorem. For the thermal
derivative apply Theorem~\ref{th:budget}. The Bernstein coefficients of the
torus $[s^n](m_G/w)$ at degree $dn$ are increasing, and are bounded by its
value at $p=1$, which is at most one by the finite moment formula.
Hence its $p$ derivative is bounded by $dn$ uniformly in the torus.
This bound is summable with $s^n$ on every compact subinterval of
$[0,1)$. Stabilisation then justifies the derivative limit.

\section{Coarse field bounds without critical exponents}\label{sec:coarse}

\subsection{A lower bound and the angular exponent}

The mean-field lower bound for the ordered magnetisation
\cite[Theorem 2.1]{DCT} gives $M(p)\ge c\sqrt{p-\pc}$ just above
$\pc$. With $K_1=\Kc$, $K_2=\Kc+h^{2/3}$ in \eqref{eq:logthermal},
\[
                 f(h)\ge c h^{1/3},\qquad 0<h\le1.
\]
Indeed $h^{-2/3}\log(1+h^{2/3}/\Kc)$ is bounded, and the
magnetisation at the larger coupling dominates its zero-field limit.
The constant may be decreased on fields bounded away from zero.
For $x=\pc-p$ small, take $h=x^{3/2}$ and compare $K(p)$ and $\Kc$
in \eqref{eq:logthermal}. It follows that
\begin{equation}\label{eq:chibound}
 \chi(p)\ge \frac{m(K(p),h)}{\tanh h}
                 \ge c\,\frac{f(h)}h\ge \frac{c'}x .
\end{equation}
The upper bound on $m/\tanh h$ in \eqref{eq:chigap} holds for all
positive fields. This proves the input used in \eqref{eq:smallcontact}.

At each strictly subcritical $K$, use joint analyticity \cite{Ott}
and let $h\downarrow0$ in the first inequality of \eqref{eq:cubic}
after dividing by $2m^3$. Expansion of \eqref{eq:stieltjes} gives
\begin{equation}\label{eq:edgeexponent}
 (1+K\partial_K\log\chi)^3
 \le -\frac{\partial_h^3 m(K,0)}{2\chi}
 =1+3\frac{\int y(1-y)^{-2}\dd\mu_p(y)}
              {\int (1-y)^{-1}\dd\mu_p(y)}
 \le 1+\frac3{1-R(p)} .
\end{equation}
If $\limsup_{x\downarrow0}\log\ell(x)/\log x<3$ then
$\ell(x)\ge x^{3-\eps}$ near zero for some $\eps>0$.
Since $1-R\sim L$, the cube root of the last bound is integrable
up to $\Kc$, contradicting \eqref{eq:chibound}. This proves the
lower bound $3/2$ when the angular exponent exists.

One may get a pointwise bound if $f(H)/f(h)\le C(H/h)^b$ for
$0<h\le H$ small and some $b<1$. Set $h=x^{3/2}$ again and
$H=\sqrt{1-R(p)}$. If $H\ge h$, \eqref{eq:chigap} and the same
temperature comparison give $f(H)\ge c(H/h) f(h)$.
Thus $H/h$ is bounded, and $L(p)=O(x^3)$. This extra ratio hypothesis
is only used for this last conclusion.

\subsection{An upper power bound}

For the individual critical ranks it suffices to have any fixed power
upper bound on $f$. We give a proof here to specify the dependence on
recent estimates. The following exponent is only a convenience.
\begin{proposition}\label{prop:rough}
On the simple cubic lattice, for $0<h\le1$,
\begin{equation}\label{eq:rough}
                  c h^{1/3}\le f(h)\le C h^{1/15}.
\end{equation}
\end{proposition}
\begin{proof}
Work at $K=\Kc$ on even tori, writing $m_l$ for the magnetisation,
$G_h(i,j)=\av{\sigma_i\sigma_j}_h$ for the full correlation and
$g_h$ for its nearest-neighbour value. All three quantities here depend
on the torus. Maxwell's identity, monotonicity and \eqref{eq:cubic} give
\begin{equation}\label{eq:gfield}
       0\le g_h-g_0=\frac2d\int_0^h\partial_K m_l(K,u)\dd u
                                   \le C m_l(K,h) h^{1/3}.
\end{equation}

We claim that
\begin{equation}\label{eq:Gmetric}
       0\le G_h(i,j)-G_0(i,j)\le \dist(i,j)^2(g_h-g_0)
\end{equation}
with graph distance. Add two vertices $a,b$, each linked to every old
vertex with coupling $h/2$, and use zero field on the enlarged graph.
Conditional on $\sigma_a\sigma_b=+1$ the even expectations on old sites
are those at $h$, and conditional on $-1$ they are those at zero.
For $Y=\sum_i c_i\sigma_i$ with $\sum_i c_i=0$, translation invariance
gives $\av{\sigma_aY}=\av{\sigma_bY}=0$. Thus
\[
  U_4(a,b,Y,Y)
  =\cov(\sigma_a\sigma_b,Y^2)
  =\frac{\Var(\sigma_a\sigma_b)}2
                 \sum_{i,j}c_i c_j(G_h-G_0)(i,j)\le0
\]
by Theorem~\ref{th:thermal}. A symmetric zero-diagonal kernel $D$
with this conditional negative definiteness is a squared Euclidean
distance. Indeed, for a base point $o$ the matrix
$(D(i,o)+D(j,o)-D(i,j))/2$ is positive semidefinite by testing the
zero-sum condition. The triangle inequality along a shortest path now
gives \eqref{eq:Gmetric}.

Let $\bar\sigma_r$ be the spin average in a cube of side $r$.
The zero-field infrared bound gives
\begin{equation}\label{eq:infrared}
          \limsup_{l\to\infty}\av{\bar\sigma_r^2}_0\le C/r .
\end{equation}
This is the critical case of the averaged infrared bound in
\cite{HouInt}. We include the Gaussian domination argument
\cite{FSS} and handle the zero frequency separately. For real offsets $v$
on the torus consider
\[
 Z_*(v)=\sum_{\sigma}
         \exp\left(-\frac K2\sum_{i\sim j}
             (\sigma_i-\sigma_j-v_i+v_j)^2\right)
\]
with each bond counted once. Reflection through opposite bond
midplanes splits the even torus in half. Each crossing kernel
$\exp[-K(u-u')^2/2]$ is positive definite in $u=\sigma_i-v_i$ and
$u'=\sigma_j-v_j$. Its tensor product and Cauchy--Schwarz give
$Z_*(v)^2\le Z_*(v_+)Z_*(v_-)$, with each half reflected to fill
the torus. There is a maximiser modulo constants by connectivity and
Gaussian decay at infinity. Choose one with the fewest nonzero gradients.
Reflecting through any such edge leaves both reflected offsets maximisers,
yet the sum of their counts is strictly less than twice the original
count. Hence $Z_*(v)\le Z_*(0)$.

Differentiation twice at zero in any real direction bounds the covariance
eigenvalue at nonzero wave vector $k$ by
$[K\lambda(k)]^{-1}$, where
$\lambda(k)=2\sum_{\nu=1}^3(1-\cos k_\nu)$.
The Fourier transform of the normalised averaging weights has modulus
at most one. The sum divided by the torus volume over $0<|k|\le1/r$
is bounded by $C/r$ using $\lambda(k)\ge c |k|^2$ on $[-\pi,\pi]^3$
and counting at most $C(j+1)^2$ mesh points in the $j$th unit shell
in lattice units. At $|k|>1/r$ use $1/\lambda\le C r^2$ and Parseval,
which gives $r^{-3}$ for the normalised sum of squared moduli.
The zero mode contributes the second moment of the full torus average.
To see that this tends to zero, for any $\eps>0$ choose $h_0>0$ with
$\Pi(\Kc,h_0)-\Pi(\Kc,0)<h_0\eps/2$, using \cite{ADS}. Exponential
Markov and spin flip make the probability of absolute average above
$\eps$ tend to zero. This proves \eqref{eq:infrared}.

In the field, $m_l^2\le\av{\bar\sigma_r^2}_h$. Apply
\eqref{eq:gfield}--\eqref{eq:infrared} and first let $l\to\infty$ to obtain
\[
           f(h)^2\le C/r+C r^2 f(h)h^{1/3}.
\]
Choose $r=\lceil(f(h)h^{1/3})^{-1/3}\rceil$. Then
$f(h)^{5/3}\le C h^{1/9}$ as required.
\end{proof}

\section{Removing the binomial average}\label{sec:unsmooth}

Take $n\ge2$, $h_n=\atanh(n^{-1/2})$, $s_n=1-1/n$ and
$m_n(p)=m(K(p),h_n)$.
Throughout this section constants may depend on a fixed compact interval
$J\subset(0,1)$ and a fixed $A<\infty$.

\begin{proposition}\label{prop:unbin}
For $p\in J$ and $|j-dnp|\le A\sqrt{n\log(2n)}$,
\begin{equation}\label{eq:unbin}
 H_n(p)\le C m_n(p),\qquad
 |b_{n,j}-H_n(p)|\le C n^{-1/6}\log^{5/2}(2n)\,m_n(p).
\end{equation}
\end{proposition}

\begin{proof}
At $s_n$ the terms in \eqref{eq:momentsetup} through $n$ give
$A_n\le C m_n/\sqrt n$ by monotonicity in the order. The same bound
holds at $\lfloor n/4\rfloor$ for $n\ge4$. The first assertion
follows from the Wallis estimates.

Take $p_\pm=p\pm B\sqrt{\log(2n)/n}$, with $B$ a sufficiently large
constant. It suffices to treat $n$ large enough that these parameters
remain in a slightly larger compact interval. Equation
\eqref{eq:logthermal} gives $m_n(p_\pm)\sim m_n(p)$ uniformly and
\[
       m_n(p_+)-m_n(p_-)\le C n^{-1/6}\sqrt{\log(2n)}\,m_n(p).
\]
Each difference $\Delta_l=A_l(p_+)-A_l(p_-)$ is nonnegative by
Theorem~\ref{th:budget}. Sum at $s_n$ to get
\begin{equation}\label{eq:sumdiff}
 \sum_{n/2\le l\le3n/2}\Delta_l
      \le C\sqrt n\, n^{-1/6}\sqrt{\log(2n)}\,m_n(p).
\end{equation}

To extract a single term, consider
$F(v)=\int x^{nv}\,\dd(\mu_{p_+}-\mu_{p_-})(x)$,
holomorphic for $\Re v>0$, with $0^{nv}=0$ there.
On $|v-1|\le3/4$ the moment bound at $\lfloor n/4\rfloor$ gives
$|F|\le C m_n(p)/\sqrt n$. On $[1/2,3/2]$ the Taylor polynomial
$Q$ at $1$ of degree $k=\lceil C_1\log(2n)\rceil$ therefore has
uniform error at most $\delta=n^{-10}m_n(p)/\sqrt n$ for $C_1$ large.
By Markov's polynomial inequality $\|Q'\|_\infty\le 2k^2\|Q\|_\infty$
on this interval. On a one-sided subinterval of length $c/k^2$ at a
point attaining the maximum modulus, $|Q|\ge\|Q\|_\infty/2$.
There are at least $c'n/k^2$ mesh points $l/n$ there, and at each
one $|Q(l/n)|\le\Delta_l+\delta$. Hence
\[
      \Delta_n\le C(k^2/n)\sum_{n/2\le l\le3n/2}\Delta_l+C k^2\delta.
\]
Combining with \eqref{eq:sumdiff} and dividing by $\beta_n$ gives the
claimed size for $H_n(p_+)-H_n(p_-)$.

Finally the monotonicity of the normalised row and binomial tail bounds
give
\[
       H_n(p_-)-O(n^{-5})\le b_{n,j}\le H_n(p_+)+O(n^{-5}).
\]
To check the directions, the lower parameter has probability at most
$O(n^{-5})$ of exceeding $j$, and the upper parameter has probability at
most $O(n^{-5})$ of falling below it. Choosing $B$ large in terms of
$A$ ensures both bounds. Since $m_n\ge\tanh h_n=n^{-1/2}$ and
$H_n(p)$ lies between these averages, the proof is complete.
\end{proof}

This is an absolute estimate on the scale of the true magnetisation.
When $p<\pc$ is fixed the average can be exponentially small, so a
relative error bound for $H_n$ would require different information.

\subsection{A polynomial lower estimate at criticality}

We use
\begin{equation}\label{eq:hypeta}
           c h^{1/3}\le f(h)\le C h^\eta,\qquad 0<h\le1
\end{equation}
with any $0<\eta\le1/3$ for which this holds.
Proposition~\ref{prop:rough} supplies $\eta=1/15$. Uniformly for
$|j-dn\pc|\le A\sqrt{n\log(2n)}$ we claim
\begin{equation}\label{eq:rawpowers}
             c' n^{-1/2+\eta}\le b_{n,j}\le C' n^{-\eta/2}.
\end{equation}
The upper bound follows from \eqref{eq:unbin}. For the lower bound
take $p_-$ as above with $p=\pc$, and put
$h=\eps n^{-3(1-\eta)/4}$ for a fixed small $\eps>0$.
Since $h^{-2/3}(\pc-p_-)\to0$, \eqref{eq:logthermal} gives
$m(K(p_-),h)\ge c_0 h^{1/3}$ for all large $n$.
Split $w\sum_l A_l(p_-)s^l$ at $l=n$. Its first part is at most
\[
 h\sum_{l<n}A_l(\pc)\le C h\sqrt n\, f(h_n)
                   \le C' h n^{(1-\eta)/2}.
\]
After division by $h^{1/3}$ this is at most $C'\eps^{2/3}$. Choose
$\eps$ small first. The tail is bounded by $A_n(p_-)/\tanh h$,
using monotonicity in the order. Hence
$H_n(p_-)\ge c_1\sqrt n\,h^{4/3}\ge c_2 n^{-1/2+\eta}$.
Binomial concentration gives the lower bound of \eqref{eq:rawpowers}.

\section{Critical isotherms from one integer rank}\label{sec:diagonal}

We now prove the remaining assertions of Theorem~\ref{th:critical}.
The same proof treats any sequence
\begin{equation}\label{eq:window}
       B_n=b_{n,j_n},\qquad |j_n-dn\pc|\le A\sqrt{n\log(2n)} .
\end{equation}
Two separate arguments are needed for existence of a logarithmic
exponent and for a limit under all changes of scale.

\subsection{Logarithmic exponents}

Suppose $f(h)=h^{\sigma+o(1)}$. By \eqref{eq:hypeta} we have
$\eta\le\sigma\le1/3$. The first bound of \eqref{eq:unbin} gives
$H_n(\pc)\le n^{-\sigma/2+o(1)}$. For any fixed $\eps>0$ take
$h=n^{-1/2-\eps}$ and split \eqref{eq:mag} at order $n$ as in the
proof of \eqref{eq:rawpowers}, now at $\pc$ itself. The first part is
at most $n^{-\eps-\sigma/2+o(1)}$, negligible compared with
$f(h)=n^{-\sigma/2-\eps\sigma+o(1)}$. The remaining terms are bounded by
$A_n(\pc)/\tanh h$. Hence
$H_n(\pc)\ge n^{-\sigma/2-\eps(1+\sigma)+o(1)}$. Let $\eps\downarrow0$.
Since
\begin{equation}\label{eq:sub}
  |B_n-H_n(\pc)|\le C n^{-1/6-\eta/2}\log^{5/2}(2n),
\end{equation}
we obtain $B_n=n^{-\sigma/2+o(1)}$.

Conversely let $B_n=n^{-r+o(1)}$. If $r>1/6$, \eqref{eq:sub} implies
$H_n(\pc)\le C n^{-b}$ for some $1/6<b<1/2$.
Summation in \eqref{eq:mag} would then give
$f(h)\le C h^{2b}$, contradicting \eqref{eq:hypeta}.
Indeed for $0<\lambda<1$,
$\sum_{n\ge1}n^{-\lambda}s^n\asymp(1-s)^{\lambda-1}$ as $s\uparrow1$
by integral comparison. Thus $r\le1/6$, and \eqref{eq:sub} gives
$H_n(\pc)=n^{-r+o(1)}$. Inserting
$A_n(\pc)=n^{-1/2-r+o(1)}$ in the same sum and bounding by powers with
arbitrarily small shifts proves $f(h)=h^{2r+o(1)}$.

\subsection{Regular variation and the constant}

Suppose $f(vh)/f(h)\to v^\sigma$ for every $v>0$.
The power bounds force $\eta\le\sigma\le1/3$, by iteration at a single
scale and monotonicity. Put $\rho=(1-\sigma)/2>0$. The measures
\[
     \frac{\sum_{l\ge0} A_l(\pc)\delta_{l/n}}
                      {\sqrt n\, f(n^{-1/2})}
\]
have Laplace transforms converging to $v^{-\rho}$ at each $v>0$.
Indeed take $s=e^{-v/n}$ in \eqref{eq:momentsetup}, so that
$h=\atanh\sqrt{1-e^{-v/n}}\sim\sqrt{v/n}$. Monotonicity handles the
asymptotically equal arguments. The compact-interval argument of
Section~\ref{sec:taub} gives convergence to
$x^{\rho-1}\dd x/\Gamma(\rho)$. By monotonicity of $A_l$,
\[
       \sqrt n\,A_n(\pc)\sim f(n^{-1/2})/\Gamma(\rho).
\]
Divide by $\sqrt n\,\beta_n\to1/\sqrt\pi$ and use \eqref{eq:sub}.
This proves \eqref{eq:criticalasymp} and regular variation of $B_n$.

For the reverse implication suppose
$B_{\lfloor un\rfloor}/B_n\to u^{-\sigma/2}$ for every $u>0$.
Iteration at $u=1/2$ gives $B_n=n^{-\sigma/2+o(1)}$.
More explicitly, take upper and lower bounds with an arbitrarily small
factor $2^{\pm\eps}$ on the limiting ratio for $n$ above a fixed
threshold. Stop halving in a fixed finite interval of strictly positive
entries, which exists by \eqref{eq:rawpowers}.
The preceding subsection implies $\sigma\in[\eta,1/3]$.
Therefore \eqref{eq:sub} is relatively negligible and
\[
      A_{\lfloor un\rfloor}(\pc)/A_n(\pc)
                       \longrightarrow u^{\rho-1}.
\]
Monotonicity gives uniform convergence on compact subintervals of
$(0,\infty)$. To justify summation, for $l\ge n$ bound the ratio by one.
For $l\le n$ and large $l$, iteration by halves bounds it by
$C(l/n)^{\rho-1-\eps}$ for $\eps\in(0,\rho)$. Indeed stop at the first
$\lfloor n/2^k\rfloor\le l$. This index is at least $(l-1)/2$ and each
ratio in the iteration is at most $2^{1-\rho+\eps}$ for large $l$.
The first fixed number of terms contribute $o(1)$ after division by
$nA_n(\pc)$, which tends to infinity. Thus for each $v>0$,
\[
   \frac1{n A_n(\pc)}\sum_{l\ge0} A_l(\pc)e^{-vl/n}
                         \longrightarrow \Gamma(\rho)v^{-\rho}.
\]
Multiplying by $\sqrt{1-e^{-v/n}}$ in the magnetisation identity and
taking ratios at $v$ and $1$ gives the limiting ratio $v^{\sigma/2}$
of magnetisations on these scales. Arbitrary small $h$ can be bracketed
between consecutive values $\atanh\sqrt{1-e^{-1/n}}$.
For any fixed positive multiplier, squeeze the scaled arguments between
the values corresponding to fixed $v$ just below and above the square of
that multiplier. Monotonicity and continuity of the limiting power give
regular variation at zero and the same constant.

\subsection{Locating the ranks without supplying the critical coupling}

Choose an integer $b>4/\eta$ and put $N=n^b$. For instance $b=61$
works with Proposition~\ref{prop:rough}.
For all $n\ge2$ define
\begin{equation}\label{eq:integerchoice}
    k_n=\min\{j:b_{N,j}\ge n^{-2}\},\qquad
    \widehat p_n=k_n/(dN),\qquad j_n=\lfloor dn\widehat p_n\rfloor.
\end{equation}
The first set is nonempty by \eqref{eq:row}. All comparisons can be
done with integers. We claim
\begin{equation}\label{eq:rankloc}
                   0<\widehat p_n-\pc=O(n^{-2})
                               \qquad\text{for all large }n .
\end{equation}
The upper estimate for $b_{N,\lfloor dN\pc\rfloor}$ in
\eqref{eq:rawpowers} gives the strict lower inequality.

For every $N,p$ we have $H_N(p)\ge c M(p)^2$. Indeed for $M>0$
take $w=c_0 M/\sqrt N$ in \eqref{eq:mag}, with $c_0$ small.
Since $A_l\le\beta_l$ the first $N$ terms contribute at most
$C c_0 M$. The rest contribute at most $A_N/w$. The sum is at least
$M$, giving the claimed bound. At $p=\pc+C_1 n^{-2}$ the ordered-phase
bound of \cite{DCT} then gives $H_N(p)\ge2n^{-2}$ for $C_1$ sufficiently
large. The binomial mass above $dN(\pc+2C_1 n^{-2})$ is at most
$\exp(-c N n^{-4})$. Consequently the cumulative rank reaches
$n^{-2}$ by that point up to rounding, which proves \eqref{eq:rankloc}.
Thus the final rank in \eqref{eq:integerchoice} differs from
$\lfloor dn\pc\rfloor$ by at most one eventually. This completes
Theorem~\ref{th:critical}. The large auxiliary row is a definition of a
sequence and carries no claim of computational efficiency.

\section{Checks, reductions and the first two diagonals}\label{sec:checks}

\subsection{A chain and a plane}

On the infinite chain the two eigenvalues of the transfer matrix are
$e^K(\cosh h\pm\sqrt{\sinh^2h+t^2})$. Thus $d=2$ and
$m/w=(1-(1-t^2)s)^{-1/2}$. This yields
\begin{equation}\label{eq:chain}
 C_n(u)=\binom{2n}n[u(2+u)]^n,\qquad
 E_n(u)=\binom{2n}n u[u(2+u)]^{n-1}\quad(n\ge1).
\end{equation}
Consequently $S(q)=\log4+\HH(2q-1)+(2-2q)\log2$ on $[1/2,1]$,
and $R(p)=1-t^2$ by either the moments or the variational formula.
The transition is at the endpoint $p=1$, outside the hypotheses of
the interior critical comparison.

For the square lattice take $d=4$. All the finite identities, the
concentration argument and the passage between regular variations are
unchanged. The torus exponent in \eqref{eq:quadrature} becomes two,
and \eqref{eq:hypeta} follows directly from the planar isotherm.
If $B_{\rm pl}$ is the magnetic amplitude in
\cite[Theorem 4]{CJNP}, in the convention where the field in the
exponent is $h$, the resulting arithmetic asymptotic is
\begin{equation}\label{eq:planar}
 \frac{C_{n,j_n}^{\rm pl}}{\binom{2n}n\binom{4n}{j_n}}
 \sim\frac{\sqrt\pi\, B_{\rm pl}}{\Gamma(7/15)}\, n^{-1/30},
 \qquad |j_n-4n p_{\rm c}^{\rm pl}|=O(\sqrt{n\log(2n)}).
\end{equation}
Hou \cite{HouTable} already obtains this constant at the central
column. Here the same asymptotic holds throughout the stated window
by \eqref{eq:unbin}. This check uses the planar isotherm as input.
Equivalently, start from the anisotropic three-direction polynomials of
Section~\ref{sec:positive} and set the vertical $p$ to zero. Factorisation
into planes is exact at every order. One must then use two degrees
$2n,2n$, which combine to $4n$ in the isotropic plane.

\subsection{The first orders and matching polynomials}

Directly from \eqref{eq:strong},
\[
 c_1=-t^d,\qquad c_2=(d+1)t^{2d}-d t^{2d-2},\qquad
 C_1(u)=2((1+u)^d-1).
\]
On the cubic lattice $E_{2,2}=44$, $E_{2,3}=70$ and $E_{2,7}=4$.
The smallest possible mark in every row is governed by the
high-temperature matching limit, studied in particular in \cite{KF,BP}.
The adjacent mark has an additional contribution from a star with
three leaves. We give the derivation because it isolates the first
departures from pure matching data.

For a large torus $G$ let $N=|V|$ and define its negative-activity
matching polynomial and deletion ratios by
\[
   P(x)=\sum_{F\ {\rm matching}}(-x)^{|F|},\qquad
   Q_D(x)=P_{G-D}(x)/P(x).
\]
These symbols are local to the present subsection. Define
\begin{equation}\label{eq:matchdef}
 a_n=-\frac2N [x^n]\,x P'(x)/P(x),\qquad
 b_n^\star=\frac1N[x^{n-2}]\sum_{i,\,T\subset N(i),\,|T|=3}
                                     Q_{\{i\}\cup T}(x)
\end{equation}
with $b_1^\star=0$. Here $N(i)$ denotes the neighbours of $i$.
The central vertex is distinguished, and the leaf set is unordered.

\begin{proposition}\label{prop:loweredge}
For the lattice, interpreting \eqref{eq:matchdef} at stabilised orders,
\begin{equation}\label{eq:match}
 C_{n,n}=2^n a_n,\qquad
 C_{n,n+1}=2^n n\left(\frac{d-1}2 a_n-b_n^\star\right).
\end{equation}
Let $\rho$ be the adjacency spectral radius of the rooted tree of
self-avoiding paths from a fixed site. Then
\begin{equation}\label{eq:weaklimit}
           S(1/d)=\log(2\rho^2),\qquad
           \lim_{p\downarrow0}\frac{R(p)}p=\frac{\rho^2}2 .
\end{equation}
\end{proposition}

\begin{proof}
For $v=\tanh K=u/(2+u)$ put $y=v(s-1)$. The usual high-temperature
expansion after removing $(2\cosh h)^N(\cosh K)^{|E|}$ is
\[
  B(y,v)=\sum_{F\subset E}(-y)^{|O(F)|/2}
                              v^{|F|-|O(F)|/2},
\]
where $O(F)$ is the set of odd-degree vertices.
Substitute $s=2x(1+u)^d/u$, so
$y=x+u((d-\tfrac12)x-\tfrac12)+O(u^2)$.
In this formal change of variables the magnetisation identity is
\begin{equation}\label{eq:matchgen}
  1+\sum_{n\ge1}\sum_{j\ge n} 2^{-n} C_{n,j}\, x^n u^{j-n}
             =1-\frac{2x}{N}\partial_x\log B(y,v).
\end{equation}
Only terms with $j\ge n$ occur by Theorem~\ref{th:budget}. On the
right the substituted polynomial $B$ has constant term one.
The exponent of $v$ in $B$ is
$\sum_i\lfloor\deg_F(i)/2\rfloor$. Its zero part is $P(y)$.
At first order there is one vertex of degree two or three, giving
\[
 [v]B(y,v)=-y\sum_{i,\,|T|=2}P_{G-\{i\}-T}(y)
         +y^2\sum_{i,\,|T|=3}P_{G-\{i\}-T}(y),
\]
where $T\subset N(i)$ in both sums. The matching deletion recursion
at $i$ in $G-k$ for $k\sim i$ gives
\[
 P_{G-k}=P_{G-i-k}-y\sum_{j\sim i,\ j\ne k}P_{G-i-j-k}.
\]
Summing over directed pairs $(i,k)$, using
$\sum_k P_{G-k}=NP-2yP'$ and
$\sum_{ik\in E}P_{G-i-k}=-P'$ for unoriented edges, yields
\[
 -2y\sum_{i,\,|T|=2}P_{G-\{i\}-T}=dNP+2(1-dy)P'.
\]
It follows that after substitution
\[
 [u]\log B(y,v)=\frac{dN}4+\frac{d-1}2\,xP'/P
               +\frac{x^2}2\sum_{i,\,|T|=3} Q_{\{i\}\cup T}.
\]
Read the first two coefficients in \eqref{eq:matchgen} to obtain
\eqref{eq:match}.

For the link between matchings and the self-avoiding path tree see
\cite{ACH}. The identity
$Q_{\{i\}}^G=(1-x\sum_{j\sim i}Q_{\{j\}}^{G-i})^{-1}$
is also the first-return recursion on the path tree.
Since $\sum_i Q_{\{i\}}=N-2xP'/P$, $a_n$ counts closed walks of
length $2n$ from the root of that tree. Finite orders stabilise by
locality. Their $2n$th roots tend to $\rho$. The upper bound follows
from the operator norm, and finite rooted subtrees give the reverse
bound by Perron--Frobenius and exhaustion by finitely supported vectors.
Now \eqref{eq:entropy} at the left endpoint gives the first assertion
of \eqref{eq:weaklimit}. Finally
$\cP(v)-v=\max_q(S(q)+(dq-1)v)$ tends to $S(1/d)$ as $v\to-\infty$
by compactness and continuity. In \eqref{eq:rate} this gives the second
assertion. No interchange of a high-temperature series with a limiting
zero is needed.
\end{proof}

\section{What remains to be determined}

The two-dimensional zero-field Pfaffian mechanism uses planar cancellation \cite{Planar}.
For an even cubic torus of side at least four with $N$ vertices, there
are $3N$ edges. A cellular embedding in an orientable surface has at most
$3N/2$ faces, since each has length at least four. Euler's formula yields
$g\ge 1+N/4$ for the genus. The standard surface expansion indexed by
$2^{2g}$ spin structures therefore has exponentially many terms. This
counts terms in that expansion only. It leaves open other reductions and
the possibility of cancellations among spin structures. The identities here keep
the field as an extra index, exploit positivity after projection to thermal
degrees, and sum over that index at the end. Their cost is the growth of
the local sets entering \eqref{eq:strong} or the deletion recurrence.
Even the exact renewal identity \eqref{eq:renew} leaves infinitely many
block types.

The variational formulae identify a specific unresolved quantity.
At saturation the exponential entropy $S$ takes its maximal possible
value $\log4+d\HH$, while $\pc$ is the first slope at which this happens.
One needs the shape just before contact and the subexponential weights
at contact. In particular it would be useful to establish regular
variation directly from the integer recurrence. The local error
\eqref{eq:entropy} by itself permits large subexponential oscillations.
Equation \eqref{eq:criticalasymp} transfers a scaling law if it exists.
Establishing existence or evaluating the exponent in dimension three
by this method would require additional information.

\medskip
\note{Finite checks.}Exact connected-support enumeration through order
seven was checked against path-tree returns and the three-leaf
correction in \eqref{eq:match}. Integer division and polynomial
convolution at these orders also check the two inequalities of
Proposition~\ref{prop:join} and the integrality and signs in
\eqref{eq:Dcycle}. A separate direct spin sum checked the cubic
inequality and the matrix assertion of Theorem~\ref{th:thermal} on
all labelled simple graphs with one to four vertices at selected
parameters. These finite checks are separate from the proofs.

\medskip
\note{Contributions and use of AI.}Yunkang Wang set the research direction
and selected the problem and manuscript for this preprint. Generative AI
(OpenAI Codex) developed the proposed mathematical arguments, carried out
computational checks and literature comparisons, and drafted and revised
the text. The proofs await independent expert review.

\end{document}